\documentclass[12pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,array,enumitem,microtype,xcolor,fancyhdr}
\usepackage[textwidth=5.78in,textheight=8.35in,centering,headheight=16pt,headsep=18pt,footskip=27pt]{geometry}
\definecolor{ink}{HTML}{162E46}
\definecolor{sea}{HTML}{00665F}
\definecolor{stone}{HTML}{466172}
\usepackage[colorlinks=true,linkcolor=sea,citecolor=sea,urlcolor=sea,pdfdisplaydoctitle,bookmarksnumbered,bookmarksopen=false]{hyperref}
\hypersetup{pdftitle={Universality and strict positivity in linear rank cones},pdfauthor={},pdfsubject={Convex geometry of subspace arrangements},pdfkeywords={linear rank inequalities, computability, exposed faces, matrix equations}}
\pdftrailerid{}
\input{glyphtounicode}\pdfgentounicode=1
\setlist{itemsep=3pt,topsep=6pt,leftmargin=*}
\allowdisplaybreaks[2]
\renewcommand{\sectionmark}[1]{\markboth{Section \thesection}{}}

\makeatletter
\renewcommand\section{\@startsection{section}{1}{\z@}{-3.3ex \@plus -1ex \@minus -.2ex}{2.1ex \@plus .2ex}{\normalfont\Large\bfseries\color{ink}\raggedright}}
\renewcommand\subsection{\@startsection{subsection}{2}{\z@}{-3.1ex\@plus -1ex \@minus -.2ex}{1.35ex \@plus .2ex}{\normalfont\large\bfseries\color{sea}\raggedright}}
\makeatother
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}

\newtheorem{definition}[theorem]{Definition}
\numberwithin{equation}{section}

\newcommand{\NN}{\mathbb N}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\RR}{\mathbb R}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\ff}{\mathbb F}
\newcommand{\fields}{\mathcal F}
\newcommand{\base}{\mathcal B}
\newcommand{\cone}{\mathcal C}
\newcommand{\face}{\mathcal E}
\newcommand{\alg}{\mathcal A}
\newcommand{\lang}{\mathcal L}
\newcommand{\rel}{\mathcal R}

\newcommand{\slet}{\Sigma}
\newcommand{\be}{\varepsilon}

\newcommand{\del}{\delta}
\newcommand{\total}{\tau}
\DeclareMathOperator{\rk}{rank}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\conv}{conv}

\DeclareMathOperator{\val}{val}
\newcommand{\arX}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\sect}[1]{Section~\ref{#1}}
\newcommand{\thm}[1]{Theorem~\ref{#1}}
\newcommand{\lem}[1]{Lemma~\ref{#1}}
\begin{document}
\thispagestyle{empty}
\begingroup
\setlength{\parindent}{0pt}
{\color{sea}\sffamily\bfseries\small CONVEX GEOMETRY \quad / \quad COMPUTABILITY}
\hfill{\small 16 December 2026}\par
\vspace{13pt}{\color{sea}\hrule height 1pt}\vspace{23pt}
{\color{ink}\fontsize{25}{30}\selectfont\bfseries
Universality and strict positivity\\in linear rank cones\par}
\vspace{24pt}
{\color{sea}\sffamily\bfseries Abstract}\par\medskip
For each positive integer $m$ we construct a fixed exposed face of a normalized linear rank cone and a rational linear map on it. The image lies above the parabola $y=x^2$. Its sections at $(a,a^2)$ realize every closed convex subset of the unit $m$-cube. The same construction works over each field and over any nonempty collection of fields.\par\medskip
For effectively closed sets the parameter is rational. One can compute a rational inequality valid on the entire cone whose zero set on the normalized base projects to the prescribed set, including the empty case. Consequently strict positivity is undecidable for a fixed number of subspaces even under a promise of nonnegative validity. The input forms lie in a fixed span of four integer forms.\par\medskip
The construction represents a binary prefix by powers of a matrix. Two injections divide dimension between writing digits and checking prefixes. A finite calculation in modules over a presented ring gives quantitative rank estimates for approximate solutions. This allows a finite penalty for leaving the face even when there is no effective bound on the duration of a general prefix check.\par
\vfill
{\color{sea}\hrule height .45pt}\vspace{8pt}
{\small\color{stone}2020 Mathematics Subject Classification\quad
52A20 \enspace 03D35 \enspace 15A03 \enspace 94A17\par}
\endgroup
\clearpage
\thispagestyle{plain}
{\small\tableofcontents}
\vfill
\noindent{\color{sea}\bfseries Reading guide.}
The main statements use only ranks of sums of subspaces.
Sections~\ref{s:words}--\ref{s:models} prove the matrix construction.
Sections~\ref{s:graph}--\ref{s:face} pass from matrices to subspaces.
The final step from a conditional to an unconditional inequality is
in Sections~\ref{s:tags}--\ref{s:penalty}.
\clearpage

\section{Results and motivation}\label{s:main}

How much geometry can occur among the rank functions of a fixed number of subspaces? Each individual arrangement gives integer data. Even after normalization each coordinate is rational. We show that closing up the set of possible data and allowing convex combinations gives sections with arbitrary compact convex geometry in a prescribed dimension. There is a single rank construction for all the sections. Only a point on a parabola needs to be specified.

The distinction between a finite arrangement and a limit of arrangements is essential. On the face that carries the construction there is no point obtained from a finite list of actual arrangements by convex combination. A linear form can be strictly positive on every individual normalized arrangement and have minimum zero on that face. Deciding whether this happens is one consequence of the construction.

\subsection{The cone and its base}

Write $[N]=\{1,\ldots,N\}$ and fix a nonempty collection $\fields$ of fields. For an arrangement of finite-dimensional subspaces $X_1,\ldots,X_N$ over one $F\in\fields$ put
\[
 r(S)=\dim_F\sum_{i\in S} X_i,\qquad S\subseteq [N].
\]
We include the zero coordinate $r(\varnothing)=0$ and write
$\total(r)=r([N])$. Take the ambient vector space to be the sum of the $X_i$. Define
\[
 \cone_N(\fields)=\overline{\operatorname{cone}\{r\}},\qquad
 \base_N(\fields)=\cone_N(\fields)\cap\{\total=1\}.
\]
Here the conic hull uses finite nonnegative real combinations. The base is compact since every coordinate lies in $[0,1]$. On the cone, $\total$ vanishes only at zero. For an individual nonzero rank vector its normalization is $r/\total(r)$.

A linear rank form is a real linear combination of the coordinates $r(S)$. Integer and rational forms refer to the coefficients in these coordinates. Constants on the base are written as multiples of $\total$. For a real number $a$ put $p(a)=(a,a^2)$.

\begin{theorem}[Universal sections]\label{t:main}
For each $m\ge1$ there are an integer $N$, an integer rank form $\del$ and rational linear maps $x,y,z$ of output dimensions $1,1,m$, with the following properties for every $\fields$.
\begin{enumerate}[label=\emph{(\roman*)}]
\item The form $\del$ is nonnegative on $\cone_N(\fields)$. The exposed face
\[
 \face=\{r\in\base_N(\fields):\del(r)=0\}
\]
is nonempty and contains no convex combination of individually normalized rank vectors.
\item The image $(x,y,z)(\face)$ is independent of $\fields$, is contained in the unit cube and satisfies $y\ge x^2$.
\item For every closed convex $K\subseteq [0,1]^m$ there is $a\in[0,1]$, independent of $\fields$, such that
\begin{equation}\label{e:fiber}
 K=\{z(r): r\in\face,\ (x(r),y(r))=p(a)\}.
\end{equation}
This includes $K=\varnothing$. If $K$ is effectively closed then a rational $a$ can be computed from a description of its open complement.
\end{enumerate}
The data $N,\del,x,y,z$ can be constructed from $m$.
\end{theorem}

A relatively open subset of the cube is \emph{effectively open} if it is the union in the cube of a computably enumerable list of open boxes with rational endpoints. Boxes may extend beyond the cube. The complement of such a set is effectively closed. We use this negative description throughout. No procedure for finding a point or deciding that there is a point is supplied.

The last condition in \eqref{e:fiber} can be imposed on $\face$ by minimizing a single affine functional, since on $\face$
\begin{equation}\label{e:tangent}
 y-2ax+a^2\total=(y-x^2)+(x-a)^2.
\end{equation}
When $K$ is nonempty the minimum is zero. We next require a form valid on the \emph{whole} cone, even at points arbitrarily close to $\face$. For this purpose the choice of binary expansions will matter.

\begin{theorem}[Effective exposure]\label{t:exp}
The data in \thm{t:main} can be chosen so that $x,y$ are integer forms. Given a program enumerating the complement of an effectively closed convex $K$ in the cube, one can compute $a\in\QQ$ and a positive integer $b$ such that
\begin{equation}\label{e:uncond}
 H=y-2ax+a^2\total+b\del
\end{equation}
is nonnegative on $\cone_N(\fields)$ for every $\fields$. On $\base_N(\fields)$ the zero set of $H$ is precisely
$\face\cap\{(x,y)=p(a)\}$. Its $z$-image is $K$. The algorithm terminates also for the empty set.
\end{theorem}

In the empty case $H$ has no zero on the base. For nonempty $K$ it exposes a nonempty face in the usual sense.

\begin{corollary}[Four forms]\label{t:strict}
There is a fixed $N$ and a list of four integer rank forms for which the following problem is undecidable. Given an integer combination of these forms, promised nonnegative on the closed cone, decide whether it is strictly positive at every nonzero point of the cone. This holds for each fixed choice of $\fields$, with the same reduction. The instances can be chosen strictly positive on every nonzero actual arrangement.
\end{corollary}
\begin{proof}
Use $m=1$. Given a computation, enumerate no boxes until it halts, then enumerate $(-1,2)$. The remaining set is the unit interval if the computation never halts and empty otherwise. Apply \thm{t:exp} and clear denominators by a positive integer. The list is $y,x,\total,\del$. Strict positivity is equivalent to halting. Every actual nonzero arrangement has positive $\del$, and the zero-set identity excludes it. The undecidability of halting gives the result \cite{Turing}.
\end{proof}

The problem asks for a uniform gap. By compactness it is equivalent to the existence of $\eta>0$ with $H\ge\eta\total$. The proof supplies weak validity in both cases. It leaves open what can be decided about weak validity by itself.

\subsection{What makes a fixed construction possible}

A short prefix of a digit stream can take arbitrarily long to reject. The challenge is to make that rejection visible at a macroscopic scale in a limit of rank vectors. Imposing equations that check the first $k$ computation steps would make the number of subspaces depend on $k$. Allocating the same amount of dimension to every step would exhaust any finite budget.

Instead we reserve a quarter of the dimension for the start of the stream. The part at depth $j$ will carry proportion $2^{-j-2}$ of total dimension. It branches according to the next letter. An injection into two copies of the next level permits the dimension to halve. A separate injection starts a check at every step and continues all checks already started. An indefinitely running check uses a summable amount of space. If it rejects after any fixed finite number of steps, the injection argument forces the mass of its input to be zero in a limit.

Different words must account for disjoint amounts of dimension even when the operators are far from diagonalizable. We force a matrix to have no fixed finite period on positive limiting dimension and separate words by polynomials in the coordinates. We also need quantitative bounds for effective exposure. We work first in arbitrary modules, where a consequence about finitely many vectors yields a finite identity with integer coefficients. This supplies rank bounds for approximate matrix solutions over all fields at once.

\section{Background and comparisons}\label{s:prior}

\subsection{Linear rank inequalities}

For an arrangement, containment of one span in another and trivial intersection of two spans can be expressed by tightness of elementary rank inequalities. The additional relations forced by representability are much subtler. The Ingleton inequality is the classical example \cite{Ingleton}. Kinser gave inequalities for increasing numbers of subspaces \cite{Kinser}. Dougherty, Freiling and Zeger investigated the cone on five variables and beyond \cite{DFZ}, and exhibited rank inequalities whose validity depends on the characteristic \cite{DFZfield}. Dependence on the characteristic is one reason for keeping the quantifier over fields explicit below.

Sun \cite{Sun} proved that for $N\ge20$ the closed linear rank cone is not semialgebraic, over each field and for any nonempty collection of fields. His result also distinguishes the conic hull from its closure. We ask what sets can be obtained by intersecting the closed cone with affine spaces and taking linear images. The construction makes no attempt to keep $N$ near 20. For $m=2$ the ordered real field expanded by one of our cones defines the natural numbers without real parameters. The proof of this consequence uses two successive restrictions to parabolas.

To put the distinction in geometric terms, a compact nonsemialgebraic convex body can have a simple system of faces. Consider a strictly convex planar body. Every proper nonempty face is a point regardless of the complexity of the boundary. In our case the face system itself must accommodate affine images of compact convex bodies with arbitrarily complicated families of extreme points. Moreover the same projection is used throughout.

\subsection{From incidences to computation}

The use of three axes and graph spaces belongs to the von Staudt tradition. K\"uhne and Yashfe proved undecidability of multilinear matroid representability \cite{KYexact}. K\"uhne, Pendavingh and Yashfe develop von Staudt constructions for multilinear and skew-linear matroids \cite{KPY}. In work particularly relevant to closure, K\"uhne and Yashfe proved undecidability of almost multilinear representability, as well as entropic representability \cite{KYalmost}. A multilinear representation prescribes the ranks of all subsets up to a common multiplier. Here we pay for a selected list of constraints by a sum of nonnegative slacks. All unspecified ranks are free to vary. This permits a quantitative decoding of matrix equations from the defect in one exposing form.

The logical form of the input also changes. The number of axes, graph spaces, relations and auxiliary spaces is fixed once the output dimension is fixed. Rational coefficients of a rank inequality encode a program. The question is about vanishing on the normalized base of a closed cone. We do not get a test of membership of an arbitrary prescribed vector in that cone from this construction.

Li \cite{Li} established undecidability results for network coding and conditional information inequalities. Yashfe \cite{Yashfe} studied recognition of integer vectors in the closure of the entropic cone. Our proof only uses linear algebra. It gives no transfer of the universal face to an entropy cone. In particular, an inequality on subspace ranks need not hold on all entropy vectors.

Two companion manuscripts, \emph{Multilinear characteristic sets of matroids} and \emph{Finite attainment and prime spectra in index coding}, use related encodings of counters by powers of a unit. Their questions concern realizable characteristics and block lengths. Here the extra task is to normalize the dimensions of all words in a branching tree while running separate checks from every level. We give the full construction and require no results from the companion manuscripts.

\subsection{Approximate representations}

The normalized rank of a difference is a natural metric for approximating algebraic relations. For background on linear sofic approximations see Arzhantseva and P\u{a}unescu \cite{AP}. Bauer, Blachar and Greenfeld study when approximate solutions can be replaced by nearby exact solutions \cite{BBG}. Our system admits arbitrarily accurate finite-dimensional solutions whenever there is an allowed digit stream, yet has no exact solution of any positive finite size. The problem here is to characterize the possible limits of several designated ranks, including in situations where no correction to an exact solution exists.

There are related distinctions between exact and limiting realizations in the theory of quantum correlations. Slofstra \cite{Slofstra} proved nonclosedness for quantum correlations. Fu, Miller and Slofstra \cite{FMS} obtained an undecidability theorem at constant size. The operators below need neither a scalar product nor positivity in the operator sense. All idempotents may be oblique, and the underlying field can be finite.

A different precedent concerns how much information a finite local rule can carry. Hochman and Meyerovitch \cite{HM} characterized the entropies of multidimensional shifts of finite type by an approximation property from above. In our setting all upper semicomputable numbers in the unit interval occur as maxima of one coordinate on a family of faces. The approximation is obtained from finitely many rejected words at a time. The source of the dimension weights is a pair of rectangular injections.

\subsection{Why exposure needs a separate argument}

There is a tempting shortcut in passing from \thm{t:main} to \thm{t:exp}. If $\del\ge0$ and $g\ge0$ on the zero set of $\del$, one might try to use compactness to conclude $g+b\del\ge0$ for some $b$. Compactness only works directly if $g$ is strictly positive there. On the compact convex set
\[
 \{(s,t): 0\le s\le1,\ s^2\le t\le1\}
\]
take $\del=t$ and $g=-s$. Every proposed finite penalty fails near the origin on the lower parabola. A related issue for conditional information inequalities is studied by Kaced and Romashchenko \cite{KR}.

For rational parameters in the construction below, a finite number of initial binary digits already proves the required weak inequality. We choose the digital representation specifically to make this possible. Ranks of selected idempotents dominate the contributions of these initial digits. We prove that domination with an error bounded by a computable multiple of $\del$. The finite computation is independent of whether the selected convex set is empty.

\section{Digit streams and finite programs}\label{s:words}

Let $s\ge1$ and $\slet=\{0,1\}^s$. A word $w=b_1\cdots b_j$ has length $|w|=j$. The empty word is $\be$. The coordinates of $b_h$ are $b_{hi}$. Put
\[
 k_i(w)=\sum_{h=1}^j 2^{j-h} b_{hi},\qquad
 q_i(w)=2^{-j}k_i(w).
\]
In particular $k_i(wb)=2k_i(w)+b_i$. A stream $\omega$ gives a point $\val(\omega)$ with coordinates $\sum_{h\ge1}2^{-h}b_{hi}$. Write $[w]$ for the streams beginning with $w$. The image of $[w]$ is the closed box
\[
 Q(w)=\prod_{i=1}^s [q_i(w),q_i(w)+2^{-j}].
\]
Both expansions of an interior dyadic value are available. The value one is represented by an infinite sequence of ones.

\begin{definition}
A rejection program takes the integers $j,k_1(w),\ldots,k_s(w)$ as input. It either enters a designated reject state after finitely many instructions or continues forever. A stream survives if the program never rejects any of its nonempty prefixes. Write $\lang$ for the set of surviving streams and $D=\val(\lang)$.
\end{definition}

No prefix closure is assumed for the set of rejections. The specification is unchanged if each run also checks every nonempty ancestor, by interleaving steps of finitely many computations. Cylinders are open and closed in the product topology. Thus $\lang$ is compact, and $D$ is compact by continuity. Either may be empty. We adopt the convention $\conv(\varnothing)=\varnothing$.

\begin{lemma}\label{l:words}
Every effectively closed subset $D$ of the cube is obtained in this way. The program can be constructed from the enumeration of its complement. One may additionally forbid any computably enumerable list of finite prefixes, provided each desired point retains at least one complete expansion.
\end{lemma}
\begin{proof}
For word $w$ wait until one enumerated open box contains all of $Q(w)$. The test on each box uses rational endpoints and strict comparisons. If a point lies in $D$ no prefix of any of its expansions can pass that test. If a point is outside $D$, some single enumerated box contains it, and every sufficiently long prefix of any expansion has its closed box inside that open box. This works at the boundary of the cube because the open boxes are taken in the ambient space. Run a comparison with the forbidden list in alternation with the box tests. The stated proviso gives the claim.
\end{proof}

\subsection{Machine conventions}

We specify the elementary operations used by a rejection program so that the resulting matrix list is unambiguous. A finite directed control graph has an initial state, a reject state and finitely many other states. The registers are nonnegative integers. A nonreject state either has a single outgoing edge or makes a zero test of one register with two outgoing edges. The edges have specified target states and updates. An update leaves every register unchanged except possibly one, which is incremented by one or decremented by one. A decrement occurs only on a branch testing that register nonzero. Extra control states allow tests and updates to be separated. Scratch registers start at zero. The input registers hold the length and integers just specified.

This convention suffices to implement ordinary enumeration programs. With an empty temporary register, repeated guarded transfers clear a source and add its content to the temporary register. One can copy a value by simultaneously adding to a second empty register and then restoring the source. Each paired action uses a fixed sequence of instructions. For a fixed base $b$ larger than the size of a tape alphabet, number its symbols from 1 to $b-1$. A stack is a natural number with the top at the units digit. Pushing symbol $h$ replaces $a$ by $ba+h$, using repeated additions into an empty register. Popping a nonempty stack divides by $b$ and records the remainder in finite control. Count decrements cyclically modulo $b$ and increment the new register on completing each cycle. Empty stacks yield the blank symbol.

Two such stacks, with the scanned symbol in the control, simulate a tape. Initialization can first write the natural inputs in unary with separators by transfer loops. Ordinary arithmetic on finite strings, the generation of rational boxes and the interleaving of computations can therefore be used in the description of a program. No small fixed bound on the number of registers is needed. For distinctions between counter-machine instruction sets see Dudenhefner \cite{Dud}.

\subsection{A first obstruction to a direct encoding}

If a counter value $h$ were represented by the scalar $h$ in the field, a test of zero would be incorrect after $p$ increments in characteristic $p$. We instead represent $h$ by the action of $U^h$ for a single invertible operator $U$. An exact finite-dimensional model over a finite field then necessarily has some period. Our finite models will only have to distinguish powers in a finite range depending on the depth. In the opposite direction we will force every fixed positive period to disappear in normalized dimension.

The length is kept even though the registers $k_i$ code all letters. Without it one cannot distinguish a prefix from the same prefix preceded by zero letters. The length also supplies an independent clock, working even for a stream consisting entirely of zeros.

\section{Finite implications and their rank costs}\label{s:cost}

This section gives the algebraic tool used to keep track of approximate solutions. It allows the vector calculations in the next sections to be exact. The price of doing so is to prove them on modules with no finiteness or field hypothesis at all.

\subsection{Presentations and evaluation}

Let $\mathcal P=\ZZ\langle X_1,\ldots,X_t\rangle$ be the free unital associative ring. A finite list $\rel$ of polynomials presents
\[
 \alg=\mathcal P/(\rel)
\]
where the ideal is two-sided. An equation $f=g$ contributes $f-g$ to the list. A rectangular matrix equation contributes each entry of the difference. The constant 1 is always evaluated by the identity. Zero rings are allowed, with the usual unital module convention.

An evaluation assigns each symbol a square matrix of size $d$ over a common field. Use the same notation for a polynomial and its evaluation when the meaning is clear. Define the total cost
\[
 \rho=\sum_{R\in\rel}\rk R.
\]
For a fixed list, a sequence of approximate solutions means evaluations with $d>0$ and $\rho/d\to0$. The fields may vary with the sequence. We need estimates at finite $d$ even when the evaluation is quite inaccurate.

A matrix $B$ of polynomials with $u$ columns acts on columns of $u$ vectors from any left $\alg$-module. When evaluated at size $d$ it acts on $(F^d)^u$. An equation $Bv=0$ can combine many side conditions by stacking rows. For instance a support restriction $Ev=v$ and a coordinate restriction $Zv=U^h v$ use the rows $1-E$ and $Z-U^h$.

\begin{lemma}[Finite implication]\label{l:imp}
Let $B,D$ be polynomial matrices with the same number of columns. Suppose
\begin{equation}\label{e:imp}
 Bv=0\quad\Longrightarrow\quad Dv=0
\end{equation}
holds in every left $\alg$-module. Then one can compute a nonnegative integer $c$ such that every evaluation satisfies
\[
 \rk(D|_{\ker B})\le c\rho .
\]
The computation needs the finite data $\rel,B,D$ and is guaranteed to terminate under the stated implication.
\end{lemma}
\begin{proof}
In the free left $\alg$-module on $e_1,\ldots,e_u$ factor out the submodule generated by the entries of $Be$, where $e$ is the column of the generators. In the quotient that column satisfies the hypothesis of \eqref{e:imp}. Thus every entry of $De$ vanishes. In other words each row of $D$ is a left linear combination of rows of $B$ over $\alg$.

Lift the coefficients to a matrix $T$ over $\mathcal P$. In every position $(i,j)$ there is a finite identity
\begin{equation}\label{e:rel}
 (D-TB)_{ij}=\sum_{\nu} f_{ij\nu} R_{ij\nu} g_{ij\nu},
 \qquad R_{ij\nu}\in\rel,
\end{equation}
with the outside factors in $\mathcal P$. All possible such data, including $T$, can be enumerated by length of finite strings. Equality in the free ring is decidable by collecting the integer coefficients of words. The existence argument guarantees that this search stops. It makes no use of a solution of the word problem for $\alg$.

Each summand at evaluation has rank at most $\rho$. A block matrix has rank at most the sum of the ranks of its blocks, as follows by writing it as a sum of single-block matrices. Take $c$ to be the total number of summands. On $\ker B$ the term $TB$ is zero, which gives the claim.
\end{proof}

The direction of multiplication matters. If $Bv=0$, multiplying a row of $B$ on the right by a new letter need not give another row killing $v$. Passing through a quotient of a \emph{left} module avoids this invalid operation. Both left and right multiples of a defining relation are legitimate as polynomial error terms in \eqref{e:rel}.

\subsection{Dimensions and maps}

Here are three ways we will use the lemma. For a polynomial matrix $B$ write $E(B)=\ker B$ at a finite evaluation. Suppose $T$ carries solutions of $Bv=0$ to solutions of $Dw=0$ in every module. Apply \lem{l:imp} with conclusion $DTv=0$. At an evaluation the space
\[
 E(B)\cap\ker(DT)
\]
has codimension at most $c\rho$ in $E(B)$. The image of that subspace under $T$ belongs to $E(D)$. In particular $\dim T E(B)\le\dim E(D)+c\rho$. The target may be an external direct sum of several kernel spaces.

Second, suppose also that the only solution of $Bv=0,\ Tv=0$ in every module is zero. Apply the lemma with the two rows of conditions stacked and conclusion $v=0$. Then
\[
 \dim(E(B)\cap\ker T)\le c'\rho,\qquad
 \dim E(B)\le\dim E(D)+(c+c')\rho.
\]
No inverse of a large evaluated block matrix has to be found to compute the constants.

Third, suppose projections in the exact argument give a splitting into several kernel spaces. Specify maps in each direction by polynomials and check the compositions are identities on solutions. Applying the preceding bounds in both directions gives dimension equality up to a computable multiple of $\rho$. For a sum of many subspaces use separate variables for all the summands. A directness proof in every module bounds the kernel of the addition map on their external sum.

\begin{example}[Reading a projection]\label{x:project}
Suppose $E^2=E$ is a consequence of the relations. Apply \lem{l:imp} with no hypotheses on $v$ to $D=E^2-E$. At every evaluation
\[
 0\le\rk E-\dim\ker(1-E)\le\rk(E^2-E)\le c\rho .
\]
Indeed every fixed vector is in the image, and the restriction of $1-E$ to that image has image $\im(E-E^2)$. This permits the use of ordinary ranks as readouts even though the evaluated matrices fail to be projections.
\end{example}

In what follows the notation $a\le b+O_*(\rho)$ means $a\le b+c\rho$ for a nonnegative integer computable from the specified finite data, uniformly in the field, evaluation and size. Equality with this notation means a two-sided bound. There is no uniformity in the length of an unspecified computation. Whenever a rejected word is used in an estimate, its finite rejecting run is available or can be obtained by running the program. This convention separates the quantitative content from the existence of a limit.

\section{The equations for a stream}\label{s:system}

Fix the rejection program from \sect{s:words}. We describe a finite presentation $\alg$. In this section the spaces will be additive subgroups. In a left $\alg$-module $W$, a letter $E$ with $E^2=E$ acts as an additive projection. Write $EW$ for its image, equivalently the subgroup of vectors satisfying $Ev=v$. It need not be an $\alg$-submodule. All the maps used on these groups are additive. In matrix evaluations the corresponding kernel spaces are vector spaces.

\subsection{Conventions for equations}

An idempotent $P$ is under $M$ if $PM=MP=P$. Two idempotents are orthogonal if both products are zero. A partition of $M$ means a list of pairwise orthogonal idempotents under $M$ summing to $M$. Each assertion in these conventions means that all the displayed or described polynomial equations are included.

A symbol $T$ from $E$ to $F$ satisfies $T=FTE$. A unit $Z$ in the corner of $E$ consists of two such symbols from $E$ to itself with
\[
 ZZ'=Z'Z=E.
\]
Inverses introduced to enforce conditions need not be included in any commutation list. An injection from $E$ to $k$ copies of $F$ consists of a column $L=(L_1,\ldots,L_k)^{\mathsf t}$ of symbols from $E$ to $F$ and a row of symbols $L'_h$ from $F$ to $E$, with
\begin{equation}\label{e:left}
 \sum_{h=1}^k L'_h L_h=E .
\end{equation}
The term injection in the presentation always includes this left inverse. In particular it holds on every module. We never infer injectivity from a comparison of finite dimensions inside a module.

\subsection{The two parts of the space}

Take a partition $M,V$ of $1$. The main part $M$ is where the next letter is chosen. The verification part $V$ runs the rejection program. Take an idempotent $P$ under $M$ and a partition $(A_b)_{b\in\slet}$ of $M$, with $P$ commuting with each $A_b$. Introduce symbols
\begin{equation}\label{e:read}
 B_i=\sum_{b:\ b_i=1} A_b\qquad (1\le i\le s).
\end{equation}
These are the only matrices whose ranks we will read at the end. Each is idempotent under $M$.

For each outgoing branch $\gamma$ of a nonreject state take an idempotent $Q_\gamma$. Together they partition $V$. Let $S_q$ be the sum for the branches leaving state $q$, and put $S_{\mathrm{reject}}=0$. An initial state may always be taken distinct from reject by prefixing an instruction. Thus the state idempotents partition $V$ with the reject summand zero. Write $q_0$ for the initial state.

Take the following coordinate symbols.
\begin{itemize}
\item A unit $U$ in the whole ring.
\item Units $C,Z_1,\ldots,Z_s$ in the corner of $M$.
\item One unit $Y_l$ in the corner of $V$ for each register of the program. Use $l=0$ for length, $l=1,\ldots,s$ for digit integers and the remaining indices for scratch registers.
\end{itemize}
The coordinates, including $U$, commute pairwise and with all the partition and start idempotents just specified. Only the coordinates themselves and the listed idempotents are being constrained in this sentence. In particular the injection components will be allowed to change the values of $C,Z_i,Y_l$.

On $P$ impose
\[
 CP=P,\qquad Z_iP=P .
\]
In the corner of $M-P$ require $(C-1)(M-P)$ to be a unit. A zero-test branch for register $l$ imposes one of two conditions. On the zero outcome require $(Y_l-1)Q_\gamma=0$. On the positive outcome require $(Y_l-1)Q_\gamma$ to be a unit in the corner of $Q_\gamma$. Each requirement for a specified expression to be a unit adds its own inverse witness.

\subsection{The three columns}

Every forward component in the following three columns is required to commute with $U$. No inverse row is required to do so. The first column $I$ injects $1$ into four copies of $P$. It ensures that the start occupies a fixed positive fraction of the available dimension.

The second column $L$ injects $M$ into two copies of $M-P$. For $h=1,2$ and every $b$ impose
\begin{align}
 C L_h A_b &= L_h U C A_b,\label{e:lclock}\\
 Z_i L_h A_b &= L_h U^{b_i} Z_i^2 A_b
             &&(1\le i\le s).\label{e:ldigit}
\end{align}
In particular summing the clock equations gives $CL_h=L_hUC$ on $MW$. No requirement ties the new letter partition to the previous letter.

The third column $J$ injects $1$ into two copies of $V$. For each $h=1,2$ require
\begin{align}
 S_{q_0}J_h A_b&=J_h A_b, \nonumber\\
 Y_0 J_h A_b&=J_h U C A_b,\label{e:jstart}\\
 Y_i J_h A_b&=J_h U^{b_i} Z_i^2 A_b
                  &&(1\le i\le s),\nonumber\\
 Y_l J_h A_b&=J_h A_b &&(l>s).\nonumber
\end{align}
For a branch $\gamma$ leading to $q'$ let $\eta_{\gamma l}$ be $1$ for increment of register $l$, $-1$ for decrement and zero for no change. Require
\begin{align}
 S_{q'}J_hQ_\gamma&=J_h Q_\gamma,\label{e:jstep}\\
 Y_l J_hQ_\gamma&=J_h U^{\eta_{\gamma l}}Y_lQ_\gamma
                   &&\text{for each }l.\nonumber
\end{align}
Here $U^{-1}$ is the designated inverse. If $q'$ is reject the first equality forces the output component to be zero.

These are all the required relations. There is just one inverse row for $J$, valid on the whole domain. In particular, restarting checks on $M$ and continuing checks on $V$ must fit together into the same two copies of $V$. Using independent left inverses on the two parts would change the dimension argument.

\begin{center}
\small
\begin{tabular}{@{}clll@{}}
\toprule
Column & Source & Target & Information carried\\
\midrule
$I$ & $1$ & $P^{\oplus 4}$ & period of $U$\\
$L$ & $M$ & $(M-P)^{\oplus2}$ & next prefix\\
$J$ & $M\oplus V$ & $V^{\oplus2}$ & new and ongoing checks\\
\bottomrule
\end{tabular}
\end{center}

The presentation is finite. Its generators include coordinates, idempotents, column and row entries, and inverse witnesses. Powers in its defining equations have bounded exponents regardless of the program's future running time. Large powers occur only in consequences used to analyze it.

\section{Distinguishing powers and words}\label{s:powers}

We work throughout this section on an arbitrary unital left $\alg$-module $W$. Equations such as $Zv=U^h v$ concern individual vectors. They do not assert diagonalization, or a spectral decomposition of $W$.

\begin{lemma}[Absence of periods]\label{l:period}
For every integer $h>0$, $U^h-1$ acts injectively on $W$.
\end{lemma}
\begin{proof}
First suppose $v\in PW$ and $U^h v=v$. For a string $\alpha$ of $j$ letters from $\{1,2\}$ write $L_\alpha$ for the composition in time order, the first component applied first. The empty composition is the identity. By \eqref{e:lclock}, commutation with $U$ and induction starting from $Cv=v$,
\[
 C L_\alpha v= U^j L_\alpha v .
\]
When $j=h$ the right side is $L_\alpha v$. Since $h>0$, this vector belongs to $(M-P)W$, where $C-1$ has an inverse. Hence all $2^h$ components vanish. Apply \eqref{e:left} at the last step to every pair of children. It gives zero for their parent. Repetition gives $v=0$.

For a general vector satisfying $U^h v=v$, each of $I_1v,\ldots,I_4v$ is in $PW$ and still has period $h$. All four vanish by the first part, and the inverse row for $I$ gives $v=0$.
\end{proof}

It follows that $U^a-U^b$ acts injectively for any distinct nonnegative integers $a,b$. Factor out the smaller power, changing the sign if needed. Products of such differences also act injectively. In particular this holds without division by any scalar depending on the field.

\subsection{Subgroups for words}

For a word $w$ of length $j$ define
\begin{equation}\label{e:word}
 E_w=\{v:\ Mv=v,\ Cv=U^jv,\ Z_iv=U^{k_i(w)}v\ (1\le i\le s)\}.
\end{equation}
We use the same notation for kernel spaces at matrix evaluations, whether exact or approximate. Put $E_{w,b}=E_w\cap\ker(1-A_b)$. The comma denotes a restriction on the next digit, whereas $E_{wb}$ denotes the space for the longer word.

\begin{lemma}\label{l:transition}
In every $W$ one has
\[
 E_\be=PW,\qquad E_w=\bigoplus_{b\in\slet}E_{w,b},
 \qquad L(E_{w,b})\subseteq E_{wb}^{\oplus2}.
\]
The last map is injective. Each $B_i$ acts as $b_i$ on $E_{w,b}$.
\end{lemma}
\begin{proof}
The equations on $P$ give one inclusion at the empty word. If $v\in E_\be$ then $(M-P)v$ is fixed by $C$ and hence vanishes by the corner inverse. The partition preserves \eqref{e:word} since each $A_b$ commutes with the coordinates. Orthogonality and the sum relation give the direct decomposition. The formula for $B_i$ is then immediate.

For $v\in E_{w,b}$, the clock on $L_hv$ acts by $U^{j+1}$. Also
\[
 Z_i L_hv=L_h U^{b_i} Z_i^2v
          =L_h U^{b_i+2k_i(w)}v
          =U^{k_i(wb)}L_hv .
\]
The support and inverse equations give the other assertions.
\end{proof}

\begin{lemma}[Directness across depths]\label{l:direct}
For every finite list of distinct words the addition map from the external sum of their $E_w$ to $W$ is injective.
\end{lemma}
\begin{proof}
Write $T_0=C$, $T_i=Z_i$ and let $n_0(w)=|w|$, $n_i(w)=k_i(w)$ for $i>0$. A word is recovered from this tuple since the length specifies how many leading zeros to keep. In a relation $\sum_w v_w=0$ choose a word $w_*$ to isolate. For every other $w$ choose one index $i(w)$ where $n_{i(w)}(w)\ne n_{i(w)}(w_*)$. Apply the product
\[
 \prod_{w\ne w_*}
 \left(T_{i(w)}-U^{n_{i(w)}(w)}\right).
\]
All factors commute. On each other term one factor kills it. On $v_{w_*}$ the product acts by the product of the corresponding differences of powers of $U$, because the $T_i$ commute with $U$. That product acts injectively by \lem{l:period}. Thus $v_{w_*}=0$. The argument works for each chosen word, including for a singleton list where the product is empty.
\end{proof}

Pairwise trivial intersections alone would not give this conclusion. The full addition map is needed when sums over many levels give the total dimension consumed by the words.

\section{Rejection and finite dimension bounds}\label{s:reject}

\subsection{One computation at a time}

For a program state $q$ and register tuple $\mathbf a$ let
\[
 F(q,\mathbf a)=\{v: S_qv=v,\quad Y_l v=U^{a_l}v
                            \text{ for every }l\}.
\]
On an arbitrary module this is an additive subgroup. When $q$ is reject it is zero. We shall only use tuples of nonnegative integers from actual runs of the program.

\begin{lemma}[Deterministic step]\label{l:step}
If the program makes the transition
$(q,\mathbf a)\longrightarrow(q',\mathbf a')$, then $J$ maps
$F(q,\mathbf a)$ injectively to $F(q',\mathbf a')^{\oplus 2}$.
\end{lemma}
\begin{proof}
The outgoing branch projections at $q$ preserve the coordinate equations defining $F(q,\mathbf a)$. If the instruction has a single branch it acts as the identity there. Otherwise suppose the tested register is $l$. If $a_l=0$, the positive branch component of a vector is killed by $Y_l-1$, so it vanishes by the inverse on that branch. If $a_l>0$, the zero branch component is killed by $U^{a_l}-1$. It vanishes by \lem{l:period}. The correct branch projection is therefore the identity on the entire subgroup.

For that branch $\gamma$ the state equation in \eqref{e:jstep} gives the right target. Each coordinate on either output acts by the power $U^{a_l+\eta_{\gamma l}}$, using commutation of $J_h$ with $U$. A decrement occurs only with $a_l\ge1$. Finally $J$ has a left inverse on all of $W$.
\end{proof}

\begin{proposition}[Exclusion of a prefix]\label{p:reject}
If the program rejects $wb$, then $E_{w,b}=0$ in every left $\alg$-module.
\end{proposition}
\begin{proof}
By \eqref{e:jstart} the map $J$ sends $E_{w,b}$ into two copies of the initial configuration subgroup for the input $wb$. This follows by the same power calculation as for $L$, with all scratch registers initially acting by $U^0$. By \lem{l:step} that subgroup injects after $t$ instructions into $2^t$ copies of the configuration subgroup at time $t$. At the time of rejection the latter is zero. The starting map from $E_{w,b}$ was injective, which proves the assertion.
\end{proof}

In particular no bound on rejection time in terms of prefix length has entered the argument. If a proof uses this proposition for finitely many specific rejections, all corresponding times are finite.

\subsection{A table of finite estimates}

Fix a matrix evaluation in size $d$. All dimensions in the remainder of this section are ordinary, unnormalized dimensions over its field. Set
\[
 m=\dim\ker(1-M),\quad v=\dim\ker(1-V),
\]
\[
 p=\dim\ker(1-P),\quad c=\dim\ker(1-(M-P)).
\]
The symbol $m$ is local to the dimension calculation and is unrelated to the output dimension of \thm{t:main}. For words and letters write
\[
 m_w=\dim E_w,\qquad a_{w,b}=\dim E_{w,b},\qquad r_i=\rk B_i .
\]
Use the kernel definitions in \eqref{e:word}, with all coordinates evaluated as given. These are integers even far from a solution.

\begin{proposition}[Finite estimates]\label{p:table}
For every finite depth $n\ge1$ and every finite list of certified rejections $wb$ of lengths at most $n$, the following bounds hold with computable constants in the sense of \sect{s:cost}.
\begin{align}
 m+v&=d+O_*(\rho), & p+c&=m+O_*(\rho),\label{e:table1}\\
 d&\le4p+O_*(\rho), &m&\le2c+O_*(\rho),\notag\\
 d&\le2v+O_*(\rho),&m_\be&=p+O_*(\rho).\label{e:table2}
\end{align}
For $|w|<n$,
\begin{align}
 \sum_b a_{w,b}&=m_w+O_*(\rho),\label{e:table3}\\
 a_{w,b}&\le2m_{wb}+O_*(\rho),\label{e:table4}\\
 a_{w,b}&\le O_*(\rho)\quad\text{if $wb$ is on the list}.\label{e:table5}
\end{align}
The bounds across levels are
\begin{align}
 \sum_{|w|\le n} m_w&\le m+O_*(\rho),\label{e:table6}\\
 \sum_{\substack{|w|<n,\ b\in\slet\\ b_i=1}}a_{w,b}
 &\le r_i+O_*(\rho),\label{e:table7}\\
 \sum_{\substack{|w|<n,\ b\in\slet\\ b_i=0}}a_{w,b}
 &\le m-r_i+O_*(\rho).\label{e:table8}
\end{align}
\end{proposition}
\begin{proof}
The fixed groups of $M,V$ split the whole module. Addition and the column $(M,V)^{\mathsf t}$ give inverse maps. The same assertion for $P,M-P$ holds on the fixed group of $M$. Use the two map bounds after \lem{l:imp} on both splittings. The three inequalities involving $d,m,p,c,v$ follow by applying those bounds to $I,L,J$. The empty-word identity follows by using the identity map in each direction in \lem{l:transition}.

Addition on the letter summands and the column of letter projections split $E_w$. The restriction of $L$ in \lem{l:transition} gives \eqref{e:table4}. For \eqref{e:table5} use the defining rows of $E_{w,b}$ in \lem{l:imp} with conclusion the identity map, by Proposition~\ref{p:reject}. The addition map in \lem{l:direct} gives \eqref{e:table6}.

For the remaining two claims take the external sum of the indicated $E_{w,b}$. By the two directness results, addition is injective in every module and has image fixed by $B_i$ in the one case and by $M-B_i$ in the zero case. The fixed groups of these two idempotents split the fixed group of $M$. Use Example~\ref{x:project} for $B_i$. This proves both bounds with the stated $r_i$, even if the raw matrices fail to act exactly on the indicated spaces.
\end{proof}

For example, to obtain the constant in \eqref{e:table7}, form a block diagonal matrix with one kernel description for each pair $(w,b)$ in the sum. Let $T$ be the row of identity blocks. For the image estimate the conclusion in \lem{l:imp} is $(1-B_i)T$. For injectivity append $T$ to the block diagonal matrix and use the identity as conclusion. Adding the two costs suffices since every fixed vector of $B_i$ is in its image. This example specifies a computation even when some individual estimates could be made far smaller by hand.

\section{Exhaustion of the dimension budget}\label{s:limit}

Take any sequence with $\rho/d\longrightarrow0$. Divide the dimension variables of the preceding section by $d$. By successive subsequences and a diagonal choice we may assume all these ratios converge, since there are countably many words and finitely many states and coordinates. We use bars for limits, so $\bar r_i$ is the limiting rank of $B_i$ divided by $d$. Every finite estimate now holds exactly in the corresponding direction. The constants for longer traces need not be bounded as the trace length grows, because we take the limit first at each finite depth.

\subsection{The first and second halvings}

From the splittings and the injections we obtain
\[
 \bar m+\bar v=1,\quad
 \bar p+\bar c=\bar m,\quad
 \bar p\ge\tfrac14,\quad
 \bar m\le2\bar c,\quad
 \bar v\ge\tfrac12 .
\]
The middle inequality $\bar m\le2(\bar m-\bar p)$ gives $\bar m\ge2\bar p\ge1/2$. Thus
\begin{equation}\label{e:halves}
 \bar m=\bar v=\tfrac12,\qquad
 \bar m_\be=\bar p=\bar c=\tfrac14.
\end{equation}
This is why the injection starting and continuing checks has domain the entire space.

Write $t_j=\sum_{|w|=j}\bar m_w$. The branch bounds and the bound across levels give
\begin{equation}\label{e:levels}
 t_0=\tfrac14,\quad t_{j+1}\ge t_j/2,\qquad
 \sum_{j=0}^n t_j\le\tfrac12\quad(n\ge0).
\end{equation}
The lower bounds $2^{-j-2}$ sum to $1/2$. If any one were strict, take a finite sum long enough that the tail of this geometric series is smaller than that excess. This contradicts \eqref{e:levels}. Hence $t_j=2^{-j-2}$ for every $j$. All the finitely many nonnegative deficits $2\bar m_{wb}-\bar a_{w,b}$ on any level sum to $2t_{j+1}-t_j=0$. Consequently
\begin{equation}\label{e:tight}
 \bar a_{w,b}=2\bar m_{wb}\quad\text{for every }w,b.
\end{equation}

\subsection{A probability on finite prefixes}

For each word define
\[
 \mu(w)=4\cdot 2^{|w|}\bar m_w.
\]
It satisfies $\mu(\be)=1$ and $\sum_b\mu(wb)=\mu(w)$. These two equalities suffice for all the uses of probability below. In particular there is no need to choose conditional probabilities at nodes of zero weight.

If $\mu(w)>0$, all its prefixes have positive weight and $w$ has a child of positive weight. A nonempty word of positive weight cannot be rejected, by \eqref{e:tight} and \eqref{e:table5} applied to its particular rejecting run if there were one. Choosing successive positive children therefore gives an infinite surviving extension. It follows at once that an approximate sequence is impossible when $\lang$ is empty.

For a fixed $i$ the limiting sums for ones and zeros in \eqref{e:table7} and \eqref{e:table8} are bounded respectively by $\bar r_i$ and $\bar m-\bar r_i$. As $n$ increases their sum tends to $\sum_j t_j=\bar m$. Both bounds must be attained in the limit. Thus
\begin{align}
 2\bar r_i
 &=2\sum_{j\ge0}\sum_{\substack{|w|=j,\ b_i=1}}\bar a_{w,b}
 \nonumber\\
 &=\sum_{j\ge0}2^{-j-1}
           \sum_{\substack{|w|=j,\ b_i=1}}\mu(wb).\label{e:digits}
\end{align}
The first summand has coefficient $1/2$, exactly the weight of the first digit.

\begin{proposition}[Soundness]\label{p:sound}
Every limit point of the vectors
\[
 d^{-1}(2\rk B_1,\ldots,2\rk B_s)
\]
along approximate solutions lies in $\conv(D)$. No positive-size exact matrix solution exists over any field.
\end{proposition}
\begin{proof}
First take a subsequence converging to the proposed limit and then the diagonal subsequence used above. At level $n$ choose one surviving extension of each positive word and mix the corresponding points of $D$ with weights $\mu(w)$. By consistency the first $n$ digit contributions are exactly those in \eqref{e:digits}. The difference in each coordinate is at most $2^{-n}$ since both remaining contributions belong to $[0,2^{-n}]$. In finite dimension the convex hull of a compact set is compact by Carath\'eodory's theorem \cite{Rock}. This proves the inclusion.

An exact solution of size $d>0$ repeated as a constant sequence would have dimension $d\,2^{-j-2}$ at each level, by \eqref{e:levels} and its equality conclusion. These are positive integers tending to zero, a contradiction.
\end{proof}

\section{Finite models over each field}\label{s:models}

We now prove the reverse inclusion at the level of streams. We give sizes and defects explicitly to show how the two columns using two copies can coexist. Let $\omega=b_1b_2\cdots$ be a surviving stream. Let $w_j$ denote its length-$j$ prefix, including $w_0=\be$. Fix a truncation depth $k\ge1$.

\subsection{Blocks and coordinates}

For the moment work over a field with a nonzero scalar $\lambda$ such that $\lambda^a\ne1$ for every positive exponent used in a clock or nonzero guard in the following finite model. We will choose that scalar after describing the runs. On every block $U$ is multiplication by $\lambda$.

The main space has blocks $M_j$ for $0\le j\le k$, with
\[
 \dim M_j=2^{k-j}.
\]
Take $P$ to select $M_0$. On $M_j$ select the letter $b_{j+1}$ and let $C,Z_i$ act respectively by $\lambda^j,\lambda^{k_i(w_j)}$. Thus $A_b$ selects all blocks with next letter $b$. In particular the last main block has a letter even though its forward maps will vanish.

For every $j$ put a separate row of verifier blocks $V_{j,h}$ for $1\le h\le k-j$. Its dimensions are
\[
 \dim V_{j,h}=2^{k-j-h}.
\]
Label the block by the configuration after $h-1$ instructions on input $w_{j+1}$. Take the branch projection for the instruction that will be executed next and evaluate the coordinates $Y_l$ by $\lambda^{a_l}$ for the register values in that configuration. All configurations are nonreject because the stream survives. Different blocks with identical configurations remain separate summands. On an empty row there is no condition to impose.

Take $M,V$ to be the projections to the two parts of this direct sum. All coordinates vanish outside their own corners, with inverses there defined by reciprocal scalars where required. The list of positive exponents to be avoided is finite, consisting of positive lengths and positive values of tested registers at these finitely many configurations. The runs are determined before the choice of field and scalar.

\subsection{The injections and the defects}

The dimensions of the main space, verification space and entire space are respectively
\begin{align}
 d_M&=2^{k+1}-1,\nonumber\\
 d_V&=\sum_{j=0}^k(2^{k-j}-1)=2^{k+1}-1-(k+1),\nonumber\\
 d_k&=2^{k+2}-k-3.\label{e:size}
\end{align}
Since $4\dim P=2^{k+2}$, the column $I$ and its left inverse can be chosen exactly. It commutes componentwise with $U$ because $U$ is scalar.

Map $M_j$ for $j<k$ isomorphically to two copies of $M_{j+1}$ by $L$. Choose an arbitrary such isomorphism, for example by sending the first and second halves of a basis to the respective copies. Set $L$ to zero on $M_k$ and outside $M$. The inverse on the indicated target blocks gives the row in \eqref{e:left}. The product of this row with the column differs from $M$ in rank one. Every transition equation is exact since the target scalars are the updated source scalars.

For $J$ regard $M_j$ as block zero of row $j$. Map each block of that row of size at least two isomorphically to two copies of the next block. Set $J$ to zero at the last block of the row, including $M_k$ on the empty verifier row. Every verifier block has exactly one predecessor in this description, so all these inverse maps define one row on $V\oplus V$. The left-inverse relation for $J$ has error rank $k+1$, one for each terminal singleton. Equations \eqref{e:jstart} and \eqref{e:jstep} are exact, including on sources sent to zero.

All remaining relations are exact. Consequently $\rho=k+2$ for the specified list with one copy of each inverse equation for the columns. The normalized readout for coordinate $i$ is
\begin{equation}\label{e:readfinite}
 \frac{2}{d_k}\sum_{j=0}^k 2^{k-j} b_{j+1,i}
 =\frac{2^{k+2}}{d_k}\,q_i(w_{k+1}).
\end{equation}
It differs from $\val(\omega)_i$ by at most
$(k+3)/d_k+2^{-k-1}$. The factor in front of the partial sum may exceed one. Only the limiting coordinates are claimed to lie in the cube.

\begin{example}[A truncation at depth three]
At $k=3$ the main blocks have dimensions $8,4,2,1$. The verifier rows have dimensions $(4,2,1)$, $(2,1)$, $(1)$ and the empty list. There are $26$ dimensions, of which $15$ are main. The $30$ dimensions in the two copies of $M$ include $16$ in copies of $P$, leaving $14$ for the second column. The two copies of $V$ have dimension $22$. Thus the last two columns lose one and four dimensions respectively, even though the last verifier state in one row could be indistinguishable from the first state of another. It is the separate choice of summands that prevents interference.
\end{example}

\subsection{Restriction of scalars}

Over any infinite field we can avoid the finitely many roots of the nonzero polynomials $X^a-1$ and $X$. This includes infinite algebraic extensions of finite fields, where there need not be an element of infinite multiplicative order. Over $\ff_q$ choose a finite extension with more elements than the sum of the degrees of those polynomials. The same argument selects $\lambda$ over the extension.

If the extension has degree $l$, restriction of scalars realizes every matrix on a space of dimension $l$ times the original dimension. Polynomial evaluation with integer coefficients commutes with this replacement. The image of every residual map and every readout has dimension multiplied by $l$, so neither the relative cost nor the normalized readouts change. See \cite{LN} for the finite-field facts. Thus over each fixed field, $\rho/d$ tends to zero and the prescribed stream is realized in the limit.

The size of the chosen extension can actually be controlled without knowing the future of a surviving stream. The input to any check started through depth $k$ has counters at most $2^{k+1}+k+1$. Each register increases by at most one per step. A common bound on the positive clock and guard exponents is $2^{k+1}+2k+2$. Avoid all exponents through this bound by using a field larger than one plus their sum. For fixed $q$ this takes extension degree $O(k+1)$. This estimate concerns construction along a given stream. It says nothing about the cost of finding one.

\begin{theorem}[Rank readouts of a finite presentation]\label{t:matrix}
From a rejection program on $s$ parallel bits one can construct a finite list of integer matrix equations and designated symbols $B_1,\ldots,B_s$ such that the possible limits of
\[
 (2\rk B_i/d)_{i=1}^s
\]
on approximate solutions over any fixed field are exactly $\conv(D)$. The set of limits remains the same when fields vary. No exact positive-size solution exists.
\end{theorem}
\begin{proof}
Proposition~\ref{p:sound} gives the upper inclusion and the nonexistence claim. We have just realized each stream over a fixed field. For a finite convex combination take the corresponding models at a common depth and a common extension if necessary, then restrict scalars. They have equal sizes. Take direct sums with nonnegative integer multiplicities whose ratios to the total multiplicity tend to the prescribed weights. Polynomial residual ranks and readout ranks add, even for polynomials with constant terms since the block identity restricts to the identity on each block. The relative errors still tend to zero. By the definition of convex hull this suffices. If there are no streams the upper inclusion already gives the result.
\end{proof}

\subsection{Why the limiting argument can coexist with finite bounds}

The construction admits a useful check on the order of limits. Some approximate models may come from words whose checks take much longer than the model's depth. For any such individual model, there is no implication that the attached words survive. In the soundness argument, for a \emph{fixed} rejected word there is a fixed finite rank cost for killing its incoming branch. Thus the branch has zero weight in every limiting distribution. Neither direction of \thm{t:matrix} exchanges a universal bound on all rejecting runs with a limit over matrix sizes.

\section{From matrix gates to rank forms}\label{s:graph}

We turn a list of matrix equations into one nonnegative rank form. We need quantitative estimates in both directions. In particular, it would not suffice to characterize the configurations in which all incidence conditions hold exactly. For the specific presentation above that would give no positive-dimensional configuration at all.

\subsection{Reducing polynomials to gates}

Keep a name for each input symbol and add a symbol for the identity. Introduce names for subexpressions so that the gates have one of the two shapes
\begin{equation}\label{e:gates}
 BA=C,\qquad A+B=C.
\end{equation}
The letters here stand for arbitrary named matrices, including repetitions. Add a zero name $O$ with $O+O=O$. A negative of $A$ is a name $N_A$ with $A+N_A=O$. Positive integer constants can be made from the identity by additions. For a relation $f=g$ use an equality gate $1\cdot f=g$ after evaluating both sides. Retain designated output names. Repeated identical terms can either be shared or given separate names.

Define $\rho_g$ as the sum of ranks of all gate residuals. We take the identity to be exact in a gate evaluation. An original evaluation extends to the gates with $\rho_g\le\rho$ by computing subexpressions exactly. Conversely the restriction of a gate evaluation to its original symbols has $\rho\le C_g\rho_g$ for a computable integer $C_g$. To see this, the zero gate bounds the rank of the designated zero. At an addition the discrepancy of the gate output from the intended expression has rank at most the gate cost plus the two input discrepancies. For a product use
\[
 BA-\widetilde B\widetilde A
   =(B-\widetilde B)A+\widetilde B(A-\widetilde A).
\]
For negation use the zero discrepancy as well. Propagate these bounds in expression order, and finally add the comparison costs. A relation involving an original symbol may of course be cyclic. Only the auxiliary computation of subexpressions needs an acyclic order.

\subsection{Elementary defects}

For two spans $X,Y$ of named spaces define
\begin{align*}
 \iota(X,Y)&=\dim(X+Y)-\dim Y,\\
 \kappa(X,Y)&=\dim X+\dim Y-\dim(X+Y).
\end{align*}
They are nonnegative integer rank forms, respectively the codimension of $X\cap Y$ in $X$ and the dimension of $X\cap Y$. Write $\Omega$ for the total span, with dimension $T=\total(r)$. We use requirements such as $X\subseteq Y$ to mean that a term $\iota(X,Y)$ is added to a sum of defects. For disjointness add $\kappa(X,Y)$. Equality of spans uses the two containments. Requiring $X$ to complement $Y$ in $Z$, when $Y\subseteq Z$ by construction, uses the three terms
\begin{equation}\label{e:complement}
 \iota(X,Z)+\kappa(X,Y)+\iota(Z,X+Y).
\end{equation}
In particular this allows $X$ to have components outside $Z$ in a configuration with positive defect. There is no hidden assumption of perfect support in the decoding argument.

\subsection{The list of spaces and tests}

Take three named axes $D_1,D_2,D_3$. Require $D_1$ disjoint from $D_2$, their sum disjoint from $D_3$, and their total sum equal to $\Omega$. For every matrix name $A$ include three spaces
\[
 G_{12}(A),\qquad G_{23}(A),\qquad G_{13}(A).
\]
For $i<j$ require $G_{ij}(A)$ to complement $D_j$ in $D_i+D_j$. For the identity name $1$ also require the graph to complement $D_i$ in this sum.

For a product gate $BA=C$ add the test
\begin{equation}\label{e:testP}
 G_{13}(C)\subseteq G_{12}(A)+G_{23}(B).
\end{equation}
Use this same test for $1\cdot1=1$, and for the two copies $1\cdot A=A$ and $A\cdot1=A$ for each name $A$. There is no requirement that the three evaluated graph spaces for one name have the same slope until these tests are used.

For each addition gate $A+B=C$ take one further named space $K_{A,B,C}$, denoted briefly by $K$. It must complement $D_2+D_3$ in $\Omega$. Add the tests
\begin{align}
 K&\subseteq G_{12}(A)+D_3,\nonumber\\
 K&\subseteq G_{13}(B)+D_2,\label{e:testA}\\
 K&\subseteq G_{13}(C)+G_{23}(1).\nonumber
\end{align}
Sum all the specified terms to give $\del$. Thus $\del$ is an integer linear form valid with nonnegative sign on every linear rank cone of the indicated arity. A list with $t$ names including constants and $l$ addition gates uses
\[
 N=3+3t+l
\]
named spaces. A repeated containment can be counted each time it is prescribed.

For a name $A$ define its rank readout
\begin{equation}\label{e:readrank}
 h_A(r)=r(D_1+G_{12}(A))-r(D_1).
\end{equation}
Here and below an expression such as $r(D_1+G_{12}(A))$ means the rank coordinate indexed by the indicated labels. It does not require a fourth type of space. All $h_A$ are nonnegative.

\subsection{A calculation with signs}

Take three copies of $F^d$ as axes. Put the graph of a matrix $A$ in the indicated pair of positions with entries $(u,-Au)$. In the quotient by $G_{12}(A)+G_{23}(B)$ the quotient coordinate can be taken as
\[
 (u,v,w)\longmapsto w+Bv+BAu.
\]
Indeed the map is onto, kills both graphs, and its kernel has their total dimension $2d$. On $(u,0,-Cu)$ the quotient coordinate is $(BA-C)u$. The defect of \eqref{e:testP} is therefore exactly $\rk(BA-C)$. This also verifies the order of the factors for a noncommuting pair.

Set $K=\{(u,-Au,-Bu):u\in F^d\}$. The first two tests in \eqref{e:testA} hold with zero cost. The quotient by $G_{13}(C)+G_{23}(1)$ is given by
\[
 (u,v,w)\longmapsto w+Cu+v .
\]
On $K$ it gives $(C-A-B)u$. Thus the third test costs $\rk(C-A-B)$. Both quotient formulas work in characteristic two. Every required complement and copy has zero cost. We have proved the following assertion for the forward construction.

\begin{proposition}\label{p:forward}
Every gate evaluation gives a subspace arrangement of total dimension $3d$, with $\del(r)=\rho_g$ and $h_A(r)=\rk A$ for every name $A$.
\end{proposition}

At zero defect the converse can be seen directly. Complementarity makes every graph a graph of a linear map. The two consecutive identity graphs are graphs of negative isomorphisms, so they identify the three axes, which have equal dimensions. The identity product test then fixes the last identity graph. The copy tests identify the slopes for every name. The first two addition tests determine both components of $K$. Now the quotient formulas give all the gates. We next bound the changes required to carry out this reconstruction when the defect is positive.

\section{Quantitative decoding of an arrangement}\label{s:decode}

We use unnormalized dimensions until the end of the proof. Write $\Delta=\del(r)$. All estimates are uniform over the field. We give a procedure for calculating the constants, since effectiveness of the last theorem depends on this point.

\begin{theorem}[Decoding]\label{t:decode}
From the finite gate list one can compute an integer $C_0\ge1$ with the following property. From any arrangement in the prescribed labels one can extract matrices of a common size $d\ge0$ with the identity exact and
\begin{align}
 |T-3d|&\le C_0\Delta,\label{e:td}\\
 \rho_g&\le C_0\Delta,\label{e:gd}\\
 |h_A(r)-\rk A|&\le C_0\Delta\qquad\text{for all names }A.\label{e:hd}
\end{align}
The extracted matrices are over the original field. The zero size case uses zero-dimensional spaces throughout.
\end{theorem}

\subsection{Bookkeeping for changes of subspaces}

For two spaces in the original ambient space put
\[
 d_s(X,Y)=\dim(X+Y)-\dim(X\cap Y).
\]
This is the sum of the two containment defects. Passing from $X$ to $Y$ can be done by deleting $\iota(X,Y)$ dimensions and adding $\iota(Y,X)$ dimensions. Conversely each one-dimensional insertion or deletion changes the distance to a fixed subspace by at most one. For example an insertion increases each of the sum dimension and intersection dimension by either zero or one. Thus $d_s$ is the minimum length of such a chain, and in particular obeys the triangle inequality. The same chain after adding a fixed subspace at each step shows
\begin{equation}\label{e:sumdist}
 d_s\left(\sum X_i,\sum Y_i\right)\le\sum d_s(X_i,Y_i).
\end{equation}
Absolute differences of dimensions are bounded by $d_s$.

Keep a nonnegative integer budget $b_X$ for each label whose current realization differs from its original realization by distance at most $b_X\Delta$. Initially all are zero. For a span $S$ put $b_S$ equal to the sum over its constituent labels. For an initially tested form $f=\sum_S c_S r(S)$ its current value is bounded above by
\begin{equation}\label{e:budget}
 \left(1+\sum_S |c_S|b_S\right)\Delta
\end{equation}
if the initial test is a single term of $\del$. For a sum of tests add the individual bounds. The same calculation without the initial 1 bounds the absolute change of a readout. A space denoting the original ambient $\Omega$ will be kept fixed during the changes and may be assigned budget zero in a test originally using that space. If the total working space is shrunk, charge the shrinkage separately.

All updates below use integers obtained by additions and multiplications of known bounds, taking maxima if desired. The estimates are allowed to be vacuous when $\Delta$ is large. They never divide by $d$.

\subsection{Making axes of equal size}

First keep $D_1$. Replace $D_2$ by a complement in it of $D_1\cap D_2$. This costs at most $\Delta$ and preserves $D_1+D_2$. Replace $D_3$ by a complement in it of its intersection with the first sum, at cost at most $\Delta$. Add to this third space a complement of the sum of the original axes in $\Omega$, at cost at most $\Delta$. The resulting axes split $\Omega$. Give the axes budgets $0,1,2$ respectively.

Let their dimensions be $d_1,d_2,d_3$. For each pair, the identity tests give a computable bound on both
\[
 \left|\dim G_{ij}(1)-d_i\right|,\qquad
 \left|\dim G_{ij}(1)-d_j\right|.
\]
Indeed for any $Y\subseteq Z$ the identity
\[
 \dim X+\dim Y-\dim Z
 =\kappa(X,Y)+\iota(X,Z)-\iota(Z,X+Y)
\]
follows by expanding the dimensions. Apply it twice with $Z=D_i+D_j$ and the two choices of $Y$. Bound the three defects by \eqref{e:budget}. Thus $|d_i-d_j|\le C_1\Delta$ for a computable $C_1$ obtained by taking the largest pairwise sum of the two complement bounds.

Take $d=\min d_i$ and choose $d$-dimensional subspaces of the three axes. Increase each axis budget by $C_1$. The new total $S$ is a direct sum, and $T-3d\le3C_1\Delta$. All spaces continue to be compared inside $\Omega$. For a complement test for $K$ replace $\Omega$ by $S$ using this same bound on their distance. No graph or $K$ needs to have been inside the shrunken total before correction.

\subsection{Repairing a single graph}

Consider a pair of disjoint spaces $D,E$ with $Z=D+E$. For any $X$ put
\[
 a=\iota(X,Z),\qquad b=\kappa(X,E),\qquad c=\iota(Z,X+E).
\]
Intersect $X$ with $Z$, losing $a$ dimensions. Its projection onto $D$ along $E$ has kernel $X\cap E$. Choose a complement to this kernel inside $X\cap Z$, losing $b$ more dimensions. The result is the graph of a partial map on a subspace of $D$. Its domain has codimension $c$, by
\[
 Z\cap(X+E)=(X\cap Z)+E.
\]
Extend the map, for example by zero on a complementary domain. The resulting full graph differs from $X$ by distance at most $a+b+c$. In this argument $E$ may be the sum of two axes.

Apply this correction to each graph and each $K$, using the appropriate complement tests and increasing budgets by the three bounds just obtained. A corrected graph now has a negative slope, by convention. For an identity graph the dimension of the kernel of this slope equals its intersection dimension with the first axis of the pair. That dimension is bounded by the current budget for the corresponding disjointness test. A square map with kernel of dimension $h$ can be made invertible by a change of rank $h$: choose a complement of the kernel, keep the map on it, and send the kernel isomorphically onto a complement of the image. This last operation costs at most $2h$ in graph distance since two maps with difference of rank $h$ agree on a subspace of codimension $h$. Increase the identity budgets accordingly.

Now identify the first two axes via the negative slope convention for $G_{12}(1)$ and then the second and third via $G_{23}(1)$. Equivalently choose an isomorphism from the first axis onto $F^d$ and transport its basis by the two slope matrices. This is only a choice of coordinates. In those coordinates the two successive slopes are identity.

\subsection{Aligning the copies}

The defect of the test for $1\cdot1=1$ is now exactly the rank of the difference between the third identity slope and the identity. This follows from the product quotient calculation in \sect{s:graph}, applied to the three current graphs without assuming any copy agreement. Replace the third identity graph by the correct one, increasing its budget by twice the current test bound.

For each remaining name use the slope of $G_{13}(A)$ as the extracted matrix $A$. The tests for $1\cdot A=A$ and $A\cdot1=A$ bound the ranks of the differences of the other slopes from $A$. Replace both graphs by copies with slope $A$, at cost twice the respective bounds. The estimates here use the current budgets after the identity changes. After these replacements every product gate defect is the rank of its residual, again by the quotient formula.

Finally a corrected $K$ has the shape
\[
 K=\{(u,-A'u,-B'u):u\in F^d\}.
\]
The first test of \eqref{e:testA} has defect $\rk(A'-A)$ by projection modulo $G_{12}(A)+D_3$, and the second has defect $\rk(B'-B)$. Replace the two components by $A,B$. The combined rank change of the map to the last two axes is at most the sum of the two ranks. Increase the budget of $K$ by twice the sum of the current bounds. The last test of \eqref{e:testA} now has defect exactly the addition residual rank.

\begin{proof}[Completion of the proof of \thm{t:decode}]
Sum the final bounds \eqref{e:budget} for the product and last addition tests to obtain a coefficient for \eqref{e:gd}. The final readout in \eqref{e:readrank} is $\rk A$ by the graph formula. Sum the two span budgets there to obtain a coefficient for each \eqref{e:hd}. Take $C_0$ to be the maximum of these coefficients, $3C_1$ and 1. The prescribed order of the changes is finite and independent of the input dimensions. In particular, a late change can increase the bound of an earlier defect, but the final tests are evaluated with all changes included. No iteration toward a simultaneous correction is required.
\end{proof}

The construction only corrects coordinates and auxiliary graphs. It leaves the resulting gate residuals as they stand. A correction of the entire matrix evaluation to an exact solution would contradict Proposition~\ref{p:sound} in the examples of interest.

\section{Identifying the exposed face}\label{s:face}

For the presentation of a rejection program, use its gate list and the rank construction of \sect{s:graph}. Define
\[
 \pi_i(r)=6h_{B_i}(r)\qquad(1\le i\le s).
\]
The factor is six because the total dimension in the forward construction is $3d$ while the desired rank is scaled by $2/d$. All these maps have integer coefficients.

\begin{theorem}[Faces for rejection programs]\label{t:face}
For every nonempty collection of fields one has
\[
 \pi\bigl(\base_N(\fields)\cap\{\del=0\}\bigr)=\conv(D).
\]
No nonzero individual arrangement has $\del=0$. All the linear data can be computed from the program, without knowing whether $D$ is empty.
\end{theorem}
\begin{proof}
Let $A$ be the set of individually normalized rank vectors and let $\overline A$ denote its closure. It is a compact subset of a finite cube. Every nonzero conic combination becomes a convex combination of members of $A$ on dividing by its total rank. For convergence to a point of the base the total ranks of the approximants tend to one, so this normalization preserves the limit. Conversely every such convex combination is in the base. By compactness of $\conv(\overline A)$ we conclude
\[
 \base_N(\fields)=\conv(\overline A).
\]
When $\del$ is zero on a convex combination the nonnegativity of $\del$ makes it zero on every term with positive weight. It suffices to identify the possible images on the zero set in $\overline A$.

Suppose $r_j/T_j$ converges to such a point. Write $\Delta_j=\del(r_j)$, so $\Delta_j/T_j\to0$. Decode each arrangement. Then $3d_j/T_j\to1$ by \eqref{e:td}, so $d_j>0$ eventually. The matrix residual sum divided by $d_j$ tends to zero by \eqref{e:gd} and gate substitution. Furthermore
\[
 \left|\frac{6h_{B_i}(r_j)}{T_j}
             -\frac{2\rk B_i}{d_j}\right|
 \le \frac{6C_0\Delta_j}{T_j}
          +2\left|\frac{3d_j}{T_j}-1\right|
\]
since $\rk B_i\le d_j$. The limiting projected vector therefore belongs to $\conv(D)$ by \thm{t:matrix}.

Conversely fix any one field in $\fields$. For each point of $\conv(D)$, \thm{t:matrix} supplies an approximate sequence over that field. Extend to gates, form the graphs by Proposition~\ref{p:forward} and normalize. The projected coordinates converge to the desired point and the normalized defect tends to zero. A subsequence of the entire rank vectors converges by compactness of the cube. Its limit is in $\overline A$ and has the required properties.

An individual arrangement with $T>0$ and $\Delta=0$ would decode to an exact solution of size $T/3>0$, impossible by Proposition~\ref{p:sound}. Nonnegativity then also excludes every finite convex combination in $A$.
\end{proof}

\begin{corollary}\label{c:one}
Given an effectively closed convex set in a cube, one can construct a normalized linear rank cone, one integer rank form valid on it and an integer linear map taking the zero section onto the set. The same data work over all fields.
\end{corollary}
\begin{proof}
Apply \lem{l:words} and \thm{t:face}. Closed convex sets equal their convex hulls.
\end{proof}

The size in this corollary depends on the describing program. We next address the two additional requirements of uniformity in the set and exposure by a single form for rational program parameters. These will use different features of the same tag space.

\section{A compact family of tags}\label{s:tags}

Fix the desired output dimension $m\ge1$. We construct a single effectively closed set in $[0,1]^{m+2}$. We use geometric coordinates $(x,y,z)$ with $z\in[0,1]^m$ and reserve $u=1-x$, $v=y$ for the digit coordinates. Reversing the first coordinate will make all coefficients of the digit readouts in our penalty proof nonnegative.

\subsection{Arbitrary closed convex sets}

Enumerate the rational closed half-spaces $H_j$ in $\RR^m$, $j\ge1$, given by nonzero rational normals and rational thresholds. Repetitions are harmless. For a sequence $\sigma\in\{0,1\}^{\NN_{>0}}$ put
\[
 a(\sigma)=\frac89+\sum_{j=1}^\infty 2\sigma_j 3^{-j-2},
 \qquad
 K(\sigma)=[0,1]^m\cap\bigcap_{\sigma_j=1} H_j .
\]
Write $A_\infty$ for the set of these parameters, a copy of the ternary Cantor set in $[8/9,1]$. The coding is injective. At the first differing digit the gap in that digit is twice the sum of the maximum possible later digits. In particular each finite cylinder is separated from the other cylinders of the same length by a positive rational gap.

\begin{lemma}\label{l:all}
Every closed convex subset of the cube is $K(\sigma)$ for some $\sigma$.
\end{lemma}
\begin{proof}
For a nonempty set $K$ take the sequence indicating all rational closed half-spaces containing $K$. For $z$ in the cube outside $K$ choose a nearest point $w\in K$. The scalar product of $z-w$ with any $t-w$, $t\in K$, is nonpositive by the one-sided derivative along the segment from $w$ to $t$. The scalar product with $z-w$ itself is strictly positive. Thus a real half-space separates $z$ strictly from $K$ with a positive margin on both sides. On the bounded cube, sufficiently small changes of the normal and threshold preserve this margin with a positive remainder. A rational half-space in the enumeration therefore excludes $z$. For the empty set use a half-space missing the cube.
\end{proof}

There is no effectivity assertion about $\sigma$ in this lemma. In particular a single real parameter can contain the requisite information about countably many half-spaces.

\subsection{An isolated parameter for each program}

Let $e=0,1,\ldots$ index all programs that may print rational open boxes. A printed string failing the format test is ignored, and a stopped program simply gives no more boxes. Let $D_e$ be the complement in the cube of the union of the boxes printed by program $e$. Neither emptiness nor convexity need be decidable. Set
\[
 a_e=2^{-e-1},\qquad A_0=\{0\}\cup\{a_e:e\ge0\},
 \qquad A=A_\infty\cup A_0 .
\]
The symbol $A_0$ here denotes the countable set of parameters and is independent of the letter projections in the matrix presentation. Define $K_a$ for $a\in A$ by
\[
 K_a=
 \begin{cases}
 K(\sigma)&a=a(\sigma),\\
 D_e&a=a_e,\\
 [0,1]^m&a=0.
 \end{cases}
\]
With the distinct indices in these cases understood, use the set
\begin{equation}\label{e:tagD}
 D_*=\{(a,a^2,z):a\in A,\ z\in K_a\}.
\end{equation}
The whole cube at zero includes all possible limits from the isolated parameters. The gap between $A_0$ and $A_\infty$ separates the two kinds of data.

\begin{lemma}[Effective compact family]\label{l:tagD}
The set $D_*$ is effectively closed, uniformly in $m$.
\end{lemma}
\begin{proof}
For the Cantor part take the finite union of closed intervals at each step of its construction. For $A_0$ retain the first finitely many isolated points and one interval from zero to the first omitted point. Taking the union of the two approximants gives decreasing finite unions of closed rational intervals with intersection $A$. Rational open intervals disjoint even in closure from some such approximant cover the complement of $A$ in $[0,1]$. For example, any point outside $A$ already misses a compact approximant, and has a relative neighborhood whose closure misses it.

The condition $y\ne x^2$ is effectively open, by comparing bounds on the two quantities over closed rational boxes. A strict inequality remains strict on some neighborhood. It remains to enumerate the failures of the conditions on $z$ at allowed parameters.

At $a_e$ choose a rational open interval containing just that point of $A$. A radius $a_e/4$ suffices. For each box printed by program $e$ forbid the product of this interval, an interval containing the entire $y$-range, and the printed box. Run the programs concurrently, for instance by executing the first $n$ programs for $n$ steps at stage $n$ and allowing repeated outputs.

For a Cantor digit $\sigma_j=1$ use the finite collection of level-$j$ cylinders with that digit. Around the closed interval of each cylinder choose a rational open interval separated from the other cylinders at this level and from $A_0$. Forbid on this neighborhood the violation of $H_j$. The strict linear inequality defining the violation is an enumerable union of boxes, since the minimum of an affine function on a closed rational box can be calculated at its vertices. Repeat over $j$. No failure is required at zero. The resulting enumerations cover exactly the relative complement, since every extension of a tag condition to an open neighborhood agrees with the intended condition on the allowed tags it meets.
\end{proof}

\subsection{Convexification preserves contact}

Set $P_*=\conv(D_*)$. This set is compact and convex. A finite mixture with weights $\lambda_i$ of points with parameters $a_i$ has
\begin{equation}\label{e:variance}
 x=\sum_i\lambda_i a_i,\qquad
 y-x^2=\sum_i\lambda_i(a_i-x)^2.
\end{equation}
Thus $y\ge x^2$, and equality holds precisely when every positive-weight parameter equals $x$. Consequently
\begin{equation}\label{e:contact}
 \{z:(a,a^2,z)\in P_*\}=
 \begin{cases}
 \conv(K_a)&a\in A,\\
 \varnothing&a\notin A.
 \end{cases}
\end{equation}
In particular a missing isolated fiber cannot be created by mixing points at nearby parameters. The use of a compact set at the start is important. An unclosed family could acquire an additional fiber on taking closure, which is unavoidable in the rank construction.

We will use \eqref{e:contact} even for programs whose remaining set is nonconvex. The construction then gives its full convex hull. For the theorem, when a program is known to describe a convex set, the hull operation changes nothing.

\section{Choosing expansions at isolated parameters}\label{s:expansions}

Transform $D_*$ by the affine map
\[
 (x,y,z)\longmapsto(u,v,z)=(1-x,y,z).
\]
It remains effectively closed since rational boxes can be reflected in their first coordinate. A program from \lem{l:words} reading $s=m+2$ parallel bits per time step can test membership in this transformed set. We add a logically independent test involving just the first two streams.

\subsection{A second closed set, now of streams}

For $a\in A_\infty$ allow all expansion pairs of $(1-a,a^2)$. For $a=a_e$ allow only the terminating binary expansions padded by zeros. For $a=0$ allow the all-one stream and the all-zero stream, in that order. Let $\mathcal T$ denote the resulting set of pairs of binary streams. A pair of finite strings of the same length is called admissible here if it has an extension in $\mathcal T$. This does not refer to any $z$-coordinate.

\begin{lemma}\label{l:tagstream}
The complement of $\mathcal T$ is an enumerable union of cylinders. In fact one can enumerate all pairs of finite strings that are not admissible.
\end{lemma}
\begin{proof}
At depth $n$ the pair at $a_e$, for $e+1\ge n$, begins with $n$ ones and $n$ zeros respectively. Indeed $1-a_e$ has $e+1$ initial ones while $a_e^2$ has its only one at position $2(e+1)$. Thus the permitted prefixes for $A_0$ form a computable finite list including the limit prefix. The isolated pairs converge to the pair at zero, so this countable family with its limit is compact.

For a pair of strings let $I,J$ be their closed dyadic intervals. There is an extension from the Cantor part precisely when
\[
 \{a\in A_\infty:1-a\in I,\ a^2\in J\}\ne\varnothing.
\]
The use of closed intervals is justified by allowing both expansions on that part. Test the same intersection at the finite closed interval approximants to $A_\infty$. For each component intersect first with $1-I$, then compare the squared endpoints with $J$ using nonnegativity. All tests are rational. If the intersection at the limit is empty, a finite test certifies this by compactness of nested closed sets. Conversely no finite failure can exclude an allowed pair.

Run these tests for every prefix missing from the finite $A_0$ list, by dovetailing. The Cantor family of stream pairs is closed because it is the inverse image of a compact graph under the continuous evaluation map. The union with the other compact family is closed. Therefore a pair outside the union has a prefix with no extension, and the procedure enumerates it.
\end{proof}

Use one fixed program testing both the transformed set and the independent prefix condition. On an input of length $n$ the latter test runs the search in \lem{l:tagstream} for that particular prefix, regardless of the other $m$ streams. It can reject even if the first test is still waiting for information from the program indexed by a tag. Every point of the transformed $D_*$ still has an expansion that passes the extra test at every depth.

\begin{proof}[Proof of \thm{t:main}]
Apply \thm{t:face} to this fixed program. Its stream values are exactly the transformed $D_*$. Write $u=\pi_1$, $v=\pi_2$ and $z=(\pi_3,\ldots,\pi_{m+2})$, and set
\[
 x=\total-u,\qquad y=v .
\]
All are integer linear forms or lists of such forms. The affine change of coordinates on $\total=1$ commutes with convex combinations, giving image $P_*$ in geometric coordinates. It is nonempty since it contains the fiber at zero. The absence of actual normalized arrangements on the face is part of \thm{t:face}. The remaining claims follow from \lem{l:all}, \eqref{e:variance} and \eqref{e:contact}, using $a_e$ for an effectively given convex set.
\end{proof}

\subsection{A finite test of a tangent inequality}

Fix $a=a_e$ and put
\[
 c_a=2a-a^2,\qquad
 g=v+2au-c_a\total.
\]
Thus $g=y-2ax+a^2\total$. Choose any computable $n$ such that
\begin{equation}\label{e:depth}
 n\ge2(e+1),\qquad
 (1+2a)2^{-n}<a^2/4.
\end{equation}
For example $n=2(e+1)+4$ works since $2^{-2(e+1)}=a^2$ and $1+2a\le2$. For a length-$n$ word set
\[
 f_a(w)=q_2(w)+2a q_1(w).
\]
The following certificate concerns only two coordinates but applies to the entire system of equations.

\begin{lemma}[Finite tangent certificate]\label{l:tangent}
One can compute a finite rejecting trace for every length-$n$ word $w$ with $f_a(w)<c_a$, uniformly from $e$. This computation requires no decision about membership in $D_e$.
\end{lemma}
\begin{proof}
Suppose the first two strings of $w$ extend to a pair in $\mathcal T$ for parameter $t$. On the complete pair the corresponding expression is
\[
 t^2+2a(1-t)=c_a+(t-a)^2 .
\]
If $t=a$ then the two streams terminate within the first $2(e+1)$ places, so the partial expression equals $c_a$. Every other parameter has distance at least $a/2$ from $a$. For the Cantor component this follows from $8/9-1/2>1/4$. On the isolated sequence the nearest smaller term is $a/2$, and zero is still farther away. Truncating the expression loses at most $(1+2a)2^{-n}$, which is strictly smaller than the available excess by \eqref{e:depth}.

Thus any word violating the inequality is rejected by the independent search, if the other search has not already rejected it. Enumerate the finite list by rational comparisons, including all possible strings in the $z$ coordinates, and simulate each run to its rejection. The termination argument applies to every member of this list.
\end{proof}

The choice to read $1-x$ rather than $x$ directly is useful because a partial digit sum gives a lower bound for a complete sum. We will have lower bounds for the ranks of the digit projections before the whole dimension budget has been exhausted. Also, allowing the nonterminating expansion of $a^2$ at an isolated tag would give a partial sum strictly below its value for every finite depth. In that case the certificate as stated would fail.

\section{A computable penalty on the whole cone}\label{s:penalty}

For the tangent form $g$ it remains to prove
\begin{equation}\label{e:penalty}
 g\ge-L\del
\end{equation}
on the entire cone for a computable nonnegative integer $L$. The finite trace certificate does not by itself say that actual measured ranks dominate the first $n$ digits. A matrix evaluation with nonzero residuals has no exact probability measure attached to it. We construct a finite system of scalar linear inequalities that relaxes every such evaluation. The crucial point is to analyze the entire zero-defect section of the relaxation, including scalar points which come from no matrix evaluation.

\subsection{A finite rational cone}

Fix $e$, the depth in \eqref{e:depth}, and the traces from \lem{l:tangent}. In this section, $T$ and $\Delta$ denote the original total rank and defect. Let $d$ be the decoded size and write $h_i=h_{B_i}(r)$ for $i=1,2$. Keep the scalar rank variables $r_i$ from Proposition~\ref{p:table} for the two decoded readouts. Thus $r_i$ and $h_i$ can differ. All scalars just listed, and $m_w,a_{w,b}$ through the chosen depth, are required to be nonnegative real numbers. Introduce inequalities
\begin{align}
 |T-3d|&\le C\Delta,& |h_i-r_i|&\le C\Delta,\label{e:LP1}\\
 4m_\be&\ge d-C\Delta,\label{e:LP2}\\
 \left|\sum_ba_{w,b}-m_w\right|&\le C\Delta,&
 a_{w,b}&\le 2m_{wb}+C\Delta,\label{e:LP3}\\
 a_{w,b}&\le C\Delta
      &&\text{if $|wb|=n$ and $f_a(wb)<c_a$},\label{e:LP4}\\
 r_i&\ge\sum_{\substack{|w|<n,\ b_i=1}}a_{w,b}-C\Delta
      &&(i=1,2).\label{e:LP5}
\end{align}
The relations in \eqref{e:LP3} range over $|w|<n$ and the letters $b$. Absolute values encode two linear inequalities each. A single integer $C$ can be computed so that these inequalities hold for every actual arrangement. Indeed \thm{t:decode} gives \eqref{e:LP1}. The gate substitution bounds $\rho$ by $C_g C_0\Delta$. Use this in Proposition~\ref{p:table}, combining $d\le4p+O_*(\rho)$ with $m_\be=p+O_*(\rho)$ to get \eqref{e:LP2}. Take the maximum of the finitely many coefficients after these substitutions. The hypotheses for every use of \eqref{e:table5} were established by computing traces. All implication searches therefore terminate.

Denote the resulting rational polyhedral cone by $\mathcal Q$. The linear form corresponding to $g$ on these variables is
\begin{equation}\label{e:scalar}
 G=6h_2+12a h_1-c_a T .
\end{equation}
One should not divide by $T$ or by $d$ in forming $\mathcal Q$. In particular if the axes collapse in decoding, $T$ need not vanish when $d$ does.

\subsection{Pruning at zero defect}

\begin{lemma}\label{l:prune}
Every point of $\mathcal Q$ with $\Delta=0$ satisfies $G\ge0$.
\end{lemma}
\begin{proof}
If $d=0$ then $T=0$, and nonnegativity of $h_1,h_2$ proves the claim. Otherwise $T=3d$ and $h_i=r_i$. Choose retained node amounts $s_w$ and branch amounts $t_{w,b}$ as follows. Begin with $s_\be=d/4\le m_\be$. At any node of depth less than $n$ for which $0\le s_w\le m_w$, select
\[
 0\le t_{w,b}\le a_{w,b},\qquad \sum_b t_{w,b}=s_w .
\]
This is possible since the upper bounds sum to $m_w$. For example take the letters in lexicographic order and take at each step the smaller of the amount remaining and the available upper bound. Put $s_{wb}=t_{w,b}/2$. By \eqref{e:LP3} it is at most $m_{wb}$. The recursion finishes at depth $n$.

Define $\nu(w)=4\cdot2^{|w|} s_w/d$. These are consistent nonnegative weights with $\nu(\be)=1$. At a node of depth $j$,
\[
 \nu(wb)=4\cdot2^j t_{w,b}/d .
\]
The distribution of the first $j+1$ letters under the leaf weights is therefore given by these numbers. In particular
\begin{align}
 \sum_{|w|=n}\nu(w) q_i(w)
 &=\sum_{j=0}^{n-1}2^{-j-1}
           \sum_{\substack{|w|=j,\ b_i=1}}\nu(wb)\nonumber\\
 &=\frac{2}{d}\sum_{\substack{|w|<n,\ b_i=1}} t_{w,b}
 \le\frac{2r_i}{d}.\label{e:lpread}
\end{align}
Every leaf failing the tangent test has weight zero by \eqref{e:LP4}. Hence the average of $f_a$ is at least $c_a$. Since both coefficients $1$ and $2a$ are nonnegative, \eqref{e:lpread} gives
\[
 \frac{2r_2+4a r_1}{d}\ge c_a.
\]
Multiplying by $3d$ gives exactly $G\ge0$.
\end{proof}

The proof did not require the upper bound on the total dimension of all the word spaces. That bound was used to get equality in the infinite digit formula. Here the lower bounds alone suffice because the finite tangent certificate is one-sided.

\subsection{Computing the coefficient}

\begin{lemma}[Finite penalty]\label{l:poly}
Let $Q$ be a cone in a nonnegative orthant given by finitely many homogeneous rational linear inequalities. Suppose one coordinate is $\Delta$, and a rational linear form $G$ is nonnegative on $Q\cap\{\Delta=0\}$. A nonnegative integer $L$ with $G+L\Delta\ge0$ on $Q$ can be computed.
\end{lemma}
\begin{proof}
Intersect $Q$ with the hyperplane on which the sum of all coordinates is one. The result is a compact polytope. If empty, $Q=\{0\}$ and $L=0$ works. Otherwise enumerate its vertices by taking full-rank systems of active constraints, including the normalizing equation, solving and checking feasibility. This works also for a polytope of lower dimension. At a vertex the active rows must have full rank, since otherwise a nonzero vector in their common kernel could be added and subtracted with sufficiently small coefficients while preserving feasibility.

Every point in the polytope is a convex combination of vertices. For completeness, if the active rows do not have full rank, choose a direction in their common kernel and intersect the line in that direction with the polytope. The current point lies strictly between the two endpoints. Each endpoint has an additional independent active constraint. Iteration ends at full rank after finitely many steps on each branch.

At each vertex with $\Delta>0$ compute $-G/\Delta$. Take the ceiling of the largest of these numbers and zero. The other vertices satisfy the required sign by hypothesis. Convexity and homogeneity finish the proof.
\end{proof}

\begin{proof}[Proof of \thm{t:exp}]
Apply \lem{l:poly} to $\mathcal Q$ and \eqref{e:scalar} using \lem{l:prune}. Every actual arrangement gives a point in this finite cone, so \eqref{e:penalty} holds there. Linear inequalities valid on the generating rank vectors extend to their conic hull and its closure by continuity. Consequently
\[
 H=g+(L+1)\del\ \ge\ \del\ \ge\ 0
\]
on the whole closed linear rank cone. If $H$ vanishes on the base, so does $\del$. On that face \eqref{e:tangent} forces $x=a,\ y=a^2$. Conversely every point on the face with these coordinates gives zero. By \eqref{e:contact} and the choice of $a_e$ the remaining projection is the prescribed convex set.

The form is rational, since $a$ is dyadic and the other forms are integral. The algorithm uses no infinite search whose termination depends on emptiness of the prescribed set. In particular the rejection traces used to construct $\mathcal Q$ concern a finite list of forbidden digit pairs and their completions, and every polynomial identity search used for that list was justified in arbitrary modules.
\end{proof}

\subsection{A finite calculation at the first tag}

For $e=0$ we have $a=1/2$, $c_a=3/4$. At depth six the target prefixes for $u,v$ are $100000$ and $010000$. Their integer values are $32,16$. A first-two-coordinate prefix fails precisely when the pair of integers $(i,j)$ satisfies $i+j<48$. There are
\[
 \sum_{i=0}^{47}(48-i)=1176
\]
such pairs before adding the $z$ digits. At the next smaller tag $1/4$ the full value of $v+u$ is $13/16$, giving excess $1/16$ over the target. The possible truncation loss is bounded by $2/64$, strictly less than that excess. The exercise illustrates the finite certificate and its cost. For $m$ additional streams there are $2^{6m}$ possible completions of each pair, and this count precedes the encoding of a single trace in the scalar constraints.

The constants produced by this construction are correspondingly large. They are upper bounds on a sufficient penalty. Neither minimality of the coefficient nor polynomial complexity of its computation is asserted.

\section{Certified outer polytopes for the projection}\label{s:outer}

There is a more general use of the finite estimates. It gives an explicit hierarchy of rational polytopes for the projection in \thm{t:face}. Every stage comes with inequalities valid on the full cone after adding computable multiples of the defect. This also explains which part of the argument depends on the special coordinates chosen for the tangent test.

\subsection{Allowing partial information about the program}

Return to an arbitrary rejection program with alphabet $\{0,1\}^s$. At stage $n\ge1$, run it for $n$ instructions on each nonempty prefix of length at most $n$. Let $W_n$ consist of the length-$n$ words that have no prefix, including the word itself, observed to reject in these simulations. Set
\begin{equation}\label{e:outer}
 P_n=\conv\bigcup_{w\in W_n} Q(w).
\end{equation}
These are computable rational polytopes, since the generating lists of box vertices are finite. An empty list gives the empty polytope. Every prefix of length $n$ of a word in $W_{n+1}$ belongs to $W_n$, so $P_{n+1}\subseteq P_n$.

\begin{proposition}\label{p:outer}
For a program with stream value set $D$,
\[
 \bigcap_{n\ge1}P_n=\conv(D).
\]
If $D$ is empty then some $W_n$ is empty. Otherwise the polytopes converge to $\conv(D)$ in Hausdorff distance.
\end{proposition}
\begin{proof}
Every surviving stream contributes its value at every stage. Conversely suppose $y_n$ is a point in a box $Q(w_n)$ with $w_n\in W_n$ for unbounded $n$. Along a subsequence all prefixes of each fixed length stabilize. This follows by successively choosing infinite subsequences from finitely many possibilities and taking the diagonal. The limiting stream has no rejected prefix, since a rejecting computation of length $t$ on a prefix of length $j$ would have been seen for all $n\ge\max\{t,j\}$. On this subsequence the points tend to the stream value since the prefix boxes shrink. This proves the assertion for emptiness and identifies all cluster points before taking convex hulls.

For a point of the intersection write a convex decomposition at each stage with at most $s+1$ such box points. Pass to subsequences for each of the finitely many choices, filling zero-weight slots by repetitions if needed, and for the weights in their compact simplex. Each limiting point lies in $D$, giving the desired convex combination. Finally, if the polytopes with nonempty limit did not converge in Hausdorff distance, a sequence in them a fixed distance from the intersection would have a cluster point. By nesting and closedness it would lie in every $P_n$, a contradiction.
\end{proof}

A general stage of this construction need not certify an exact supporting inequality of the limiting set. For example take a program with a single surviving stream, the binary expansion of $1/3$. The length-$n$ box containing that stream still extends strictly to its right at every finite stage. Every $P_n$ will contain values larger than $1/3$. Exact tangency in \sect{s:expansions} was obtained by terminating expansions together with a separation margin.

\subsection{An inequality certificate with signed coefficients}

\begin{theorem}\label{t:outer}
Let $\ell(z)=b+\sum_{i=1}^s c_i z_i$ have rational coefficients. If $\ell\ge0$ on $P_n$, a nonnegative integer $L$ can be computed from $n$, the program and $\ell$ such that
\begin{equation}\label{e:outerlift}
 b\total+\sum_i c_i\pi_i + L\del\ \ge\ 0
\end{equation}
on the whole cone, for every choice of fields. If $P_n$ is empty the assertion holds for every such $\ell$.
\end{theorem}
\begin{proof}
Use the finite scalar cone of \sect{s:penalty} with the following changes. Take all $s$ readouts and all rejections observed by stage $n$, at their actual prefix lengths. Include both \eqref{e:table7} and \eqref{e:table8}. Include the splittings and inequalities for $m,v,p,c$ in Proposition~\ref{p:table}, with these letters used only as local dimension variables. Use the same substitution to convert all errors to multiples of $\Delta$. This is again a finite computable rational polyhedral cone.

At $\Delta=0$, \eqref{e:halves} in unnormalized form gives $m=d/2$. In particular $0\le r_i\le d/2$ by the bound for zeros. When $d=0$ all the readouts vanish and the assertion holds. If $d>0$ prune as in \lem{l:prune}. A rejected incoming branch has zero amount, and hence no descendant of that branch receives positive retained weight. Every positive leaf thus belongs to $W_n$. If this set is empty the case $d>0$ is impossible.

Let $\bar q_i=\sum_{w\in W_n}\nu(w)q_i(w)$. Equation \eqref{e:lpread} gives $\bar q_i\le 2r_i/d$. The same calculation with zeros instead of ones and the complement bound gives
\[
 1-2^{-n}-\bar q_i
 \le 2(m-r_i)/d=1-2r_i/d.
\]
Consequently the vector $(2r_i/d)_i$ belongs to the box
$\bar q+[0,2^{-n}]^s$. That box is contained in $P_n$, since for any $h$ in the indicated small cube we have
\[
 \bar q+h=\sum_{w\in W_n}\nu(w)(q(w)+h)
\]
and each term inside parentheses belongs to $Q(w)$. This argument treats all coordinates simultaneously, including the correlations among their first $n$ digits.

By hypothesis the scalar form $bT+6\sum_i c_i h_i$ is nonnegative at $\Delta=0$, as is seen by multiplying $\ell((2r_i/d)_i)$ by $3d$. Apply \lem{l:poly} and extend the resulting inequality from individual arrangements to the closed cone.
\end{proof}

\begin{corollary}\label{c:strictface}
For the fixed presentation of any rejection program, strict positivity of a rational affine functional on the projected zero face is semidecidable. In each positive case one can compute a rational $\eta>0$ and an integer $L\ge0$ for which the left side of \eqref{e:outerlift} is at least $\eta\total$.
\end{corollary}
\begin{proof}
Search over stages and positive dyadic numbers $\eta$ for $\ell\ge\eta$ on all vertices of $P_n$, allowing empty vertex lists. If the functional is strictly positive on the compact nonempty limit, its minimum is positive and Proposition~\ref{p:outer} guarantees success. In the empty case the search also succeeds. Conversely such a stage proves the asserted strict inequality on the projection. Apply \thm{t:outer} to $\ell-\eta$.
\end{proof}

This is a statement about a fixed \emph{projected face} with a particular finite description. It does not imply that the full normalized linear rank cone admits computable outer polytopes converging to it. Nor does it decide positivity on the full base for an input with an already specified penalty coefficient. In \eqref{e:outerlift} the coefficient is part of the output.

\subsection{Quantitative use on nearly incident arrangements}

Suppose $P_n$ is nonempty. For a rational vector $c$ define $b_n=\max_{z\in P_n} c\cdot z$. The computation above yields $L_n$ for which every normalized rank vector satisfies
\begin{equation}\label{e:nearly}
 c\cdot\pi(r)\le b_n+L_n\del(r).
\end{equation}
A useful consequence is a finite test for a proposed measurement of readout ranks. If the measured value exceeds the computed $b_n$ by $\gamma>0$, the defect must be at least $\gamma/(1+L_n)$. The constants can be large, but the conclusion applies at every ambient dimension. In particular one need not specify in advance how large the matrices used in a putative approximation will be.

For an example with both signs, take $s=2$ and a program rejecting words as soon as it observes any position at which the first digit is one and the second zero. Suppose at a given simulation stage all prefixes up to length $j$ with such a violation have been rejected, where $j\le n$. At each surviving leaf $q_1(w)-q_2(w)$ has nonpositive contribution through depth $j$. The remaining digits and the closed box leave at most $2^{-j}$ for the possible increase. Thus
\[
 \pi_1(r)-\pi_2(r)\le 2^{-j}\total(r)+L\del(r)
\]
for a computable $L$. In the zero section the inequality with the term $2^{-j}$ removed follows by passage to the limit. A bound on $L$ independent of $j$ would be a separate assertion.

\section{Computability of support and positivity}\label{s:compute}

We record the computability consequences using the standard convention that a decision problem is semidecidable if a procedure halts exactly on its positive instances. A set is computably enumerable if it can be listed by a program, equivalently if membership is semidecidable. We say a problem is complete for a class under computable many-one reductions if it belongs to the class and every problem in that class can be translated into it by a total computable map preserving yes and no answers. For background see \cite{Soare}.

\subsection{An exact range of optima}

A real number is upper semicomputable if it is the limit of a computable nonincreasing sequence of rational numbers. Consider $m=1$ and the fixed forms from the construction of \thm{t:exp}. Let $H_e$ be the form produced by the proof for program $e$. Our algorithm for $H_e$ used only the two tag streams in \lem{l:tangent}. It therefore applies also when $D_e$ is nonconvex. For each $e$ with a nonempty zero set in the base, put
\[
 \beta_e=\max\{z(r):r\in\base_N(\fields),\ H_e(r)=0\}.
\]
The number is independent of the field collection by \eqref{e:contact}.

\begin{theorem}\label{t:max}
The possible $\beta_e$ are exactly the upper semicomputable reals in $[0,1]$. An index for a decreasing rational approximation can be computed from $e$ under the nonemptiness promise, and conversely a face can be computed from such an approximation.
\end{theorem}
\begin{proof}
The projection of the zero set is $\conv(D_e)$, so the maximum is $\max D_e$. At time $n$ remove from the unit interval the finitely many open intervals printed in the first $n$ steps by program $e$. The complement is a finite union of closed intervals with rational endpoints, allowing singletons, decidable by sorting endpoints. Its maximum exists under the promise and is rational. These maxima decrease. For each fixed stage all subsequent maxima lie in that stage's closed remainder. The limit therefore belongs to $D_e$ and must be its maximum.

Conversely let $b_n$ decrease to $b\in[0,1]$. Clip the approximants to the unit interval and print $(b_n,2)$ at stage $n$. The remainder is $[0,b]$. Produce the corresponding $H_e$. No calculation of $b$ to a prescribed two-sided accuracy is needed.
\end{proof}

\begin{example}[A fixed noncomputable maximum]\label{x:noncompute}
Let $S$ be the set of program indices for which the program halts on its own index. Then
\[
 b=1-\sum_{j\in S}2\cdot3^{-j-1}
\]
is upper semicomputable by finite simulations. If $b$ were computable, the digits of $1-b$ in this separated encoding would decide membership in $S$. After removing earlier terms, the remaining sum is at most $3^{-j-1}$ if $j\notin S$ and at least $2\cdot3^{-j-1}$ if $j\in S$. Approximating to less than one third of the gap suffices. Thus one fixed rationally exposed nonempty face has a noncomputable maximum of an integer rank form.
\end{example}

It follows in particular that there is no algorithm that, given a rationally exposed nonempty face by its nonnegative rational exposing form and an accuracy, always approximates the maximum of this fixed coordinate to that accuracy. Even for the single form of Example~\ref{x:noncompute} such an approximation procedure would compute $b$.

\subsection{A fixed projected face}

We next distinguish the complexity of strict and weak comparisons on the projection itself. Take $m=1$ and use geometric coordinates $(x,y,z)$ on the fixed $P_*$. A predicate of class $\Pi^0_2$ has the form
$\forall j\,\exists k\,R(i,j,k)$ with $R$ a computable predicate of natural numbers. We give the reductions explicitly.

\begin{theorem}\label{t:complexity}
For rational affine forms $f$ in three variables the following hold on this single compact convex set.
\begin{enumerate}[label=\emph{(\roman*)}]
\item The predicate $\min_{P_*} f>0$ is complete for the computably enumerable sets.
\item The predicate $\min_{P_*} f\ge0$ is $\Pi^0_2$-complete.
\end{enumerate}
Both predicates can be stated equivalently on the fixed face $\face$ by composing with its three readouts.
\end{theorem}
\begin{proof}
For the upper bounds, reflect the first coordinate back to $u$ and use Corollary~\ref{c:strictface}. The weak comparison holds exactly when $f+2^{-j}$ passes the strict comparison for every $j\ge1$. The existential variable $k$ bounds the running time of that semidecision. The equivalence between the face and the projection is exact by \thm{t:main} and its construction.

For hardness of the strict comparison let a program remove the entire unit interval if a chosen semidecision succeeds and otherwise remove nothing. Its program index $e$ is computable from the input by writing the latter into the program. Then
\[
 f(x,y,z)=y-2a_e x+a_e^2
\]
has minimum zero if the semidecision does not succeed. If it succeeds, the entire fiber is missing and $f$ has strictly positive minimum by compactness and \eqref{e:variance}.

For the weak comparison take an arbitrary computable $R$ as above and fix its input $i$. At stage $t$ compute the largest $l\le t$ such that for every $j<l$ there is a $k\le t$ with $R(i,j,k)$. Denote it by $l_t$. These integers are nondecreasing. Print the open interval $(2^{-l_t},2)$. The remaining set is $[0,b]$ with $b=\lim_t2^{-l_t}$. It is $\{0\}$ exactly when the given $\Pi^0_2$ predicate holds.

Let $e$ be the index just obtained and write $a=a_e$. Test the rational affine form
\begin{equation}\label{e:weak}
 f(x,y,z)=\frac4{a^2}(y-2ax+a^2)-z .
\end{equation}
On any generating point of $D_*$ with parameter different from $a$, the parenthesis is at least $a^2/4$, whereas $z\le1$. At $a$ the expression reduces to $-z$. It is nonnegative throughout this fiber exactly when $b=0$. Since an affine form is nonnegative on a set exactly when it is nonnegative on its convex hull, this completes the reduction.
\end{proof}

The reduction for weak validity uses a negative coefficient of $z$ and a possibly unbounded wait for information about whether the endpoint tends to zero. The finite tangency argument did not produce a uniform effective coefficient for this reduction on the full cone. There is a concrete obstruction to such a conclusion.

\begin{proposition}\label{p:obstruction}
Fix any finite field and the face above. There is no total computable transformation of arbitrary rational affine forms on $P_*$ into rational rank forms on the full cone over this field that preserves and reflects weak nonnegativity.
\end{proposition}
\begin{proof}
On the full cone, failure of a rational homogeneous inequality is semidecidable over the fixed finite field. Enumerate all ambient dimensions and all finite lists of spanning matrices for the named subspaces in each dimension, and compute each rank by elimination. If no individual vector violates the inequality, neither the conic hull nor its closure violates it. Thus the negative instances can be listed.

On $P_*$, take a program printing nothing until a given computation halts and then leaving only $\{0\}$ in its fiber. The form \eqref{e:weak} is valid exactly when the computation halts. If the proposed transformation existed, nonhalting would be semidecidable as well as halting, a contradiction.
\end{proof}

This gives a reason the two signs in \eqref{e:lpread} matter. A general effective theorem extending all weak inequalities from the face to the entire cone, with a computable prescription also on invalid inputs, would imply the impossible transformation just excluded.

\subsection{No computable rate for the outer polytopes}

Consider the fixed sequence of polytopes from Proposition~\ref{p:outer} for the universal program, reflected into geometric coordinates. Its intersection is $P_*$. The sequence is computable and nested.

\begin{corollary}\label{c:rate}
There is no computable function $n(k)$ for which the Hausdorff distance of the stage-$n(k)$ polytope from $P_*$ in the maximum norm is at most $2^{-k}$ for every $k$.
\end{corollary}
\begin{proof}
For a program which empties the fiber just when a given computation halts, the tangent $y-2ax+a^2$ has minimum either zero or at least $a^2/4$ on $P_*$. The latter bound follows from the tag spacing on $D_*$ and linearity on the convex hull. The Lipschitz constant in the maximum norm is at most $1+2a$. A computable rate would let us choose a stage giving error less than $a^2/8$ for the minimum, then compute that stage's minimum by testing rational vertices. This would decide halting.
\end{proof}

In particular a computable description by nested polytopes and a computable approximation in Hausdorff distance are very different requirements here. The former is sufficient to certify every true strict inequality, even though a required stage for a prescribed geometric accuracy cannot in general be computed.

\section{Definability and exposed faces}\label{s:logic}

For this section expand the ordered real field by a predicate for $\cone_N(\fields)$ in its rank coordinates. Definability refers to first-order formulas in this expansion. Rational coefficients can be cleared using integers and hence do not require extra parameters. In particular $\base_N(\fields)$, $\face$, its image and the contact relation \eqref{e:contact} are definable without additional parameters. The formulas can have very many variables, since $N$ from the construction may be large.

\subsection{A direct obstruction to o-minimality}

Recall that in an o-minimal expansion of an ordered field every definable subset of the line is a finite union of points and intervals \cite{vdD}. For $m=1$ take the set
\[
 B=\{a\in[0,1]:\exists r\in\face,\ x(r)=a,\ y(r)=a^2\}.
\]
It is contained in $A$, which has empty interior. To see this for the Cantor portion use the level-$n$ intervals, whose maximum length tends to zero and which have positive gaps between them. The countable portion consists of isolated points and their single limit, in a separate interval. On the other hand $B$ is infinite. There are infinitely many half-spaces containing the entire cube. Set every digit to zero except a single digit for any one of those half-spaces and use \eqref{e:contact}. The resulting parameters are distinct and in $B$.

Thus the cone for this $N$ is not definable in any o-minimal expansion of the real field, even allowing real parameters in a proposed definition. In particular it cannot be semialgebraic. This proof uses no algorithmic assumption about a presentation of the proposed structure.

\subsection{Recovering arbitrary compact sets on the line}

The convexity requirement in \thm{t:main} can itself be removed from a definability statement using a second parabola. For a compact set $S\subseteq[0,1]$, define
\[
 K(S)=\conv\{(t,t^2):t\in S\}.
\]
This is compact, again by the finite-dimensional convex hull theorem. By the same variance calculation as in \eqref{e:variance},
\begin{equation}\label{e:second}
 \{t\in[0,1]:(t,t^2)\in K(S)\}=S .
\end{equation}

\begin{proposition}\label{p:compact}
For $N$ obtained with $m=2$, one formula with one real parameter defines all compact subsets of $[0,1]$. Every effectively closed subset of this interval is definable by that formula with a computable rational choice of parameter from its negative description.
\end{proposition}
\begin{proof}
For the first claim use the formula
\[
 \exists r\in\face\quad
 x(r)=a,\quad y(r)=a^2,\quad z_1(r)=t,\quad z_2(r)=t^2
\]
together with $0\le t\le1$. Choose $a$ for the convex set $K(S)$ and apply \eqref{e:second}.

For the second claim it suffices to give the program for the compact graph itself, before convexification. The complement of that graph in the square is the union of the sets $z_2\ne z_1^2$ and $z_1\notin S$. Both are effectively open. For the first enumerate boxes on which the squared first interval and second interval are separated by a positive gap, checking endpoints and the possible minimum at zero. For the second use the given enumeration and an interval covering the whole second coordinate. Use the resulting index $e$ and $a=a_e$. Equation \eqref{e:contact} performs precisely the convexification needed for \eqref{e:second}.
\end{proof}

\begin{corollary}[Arithmetic]\label{c:arith}
For a fixed $N$, over each choice of $\fields$, the expansion by $\cone_N(\fields)$ defines the natural numbers without real parameters. Its first-order theory is undecidable.
\end{corollary}
\begin{proof}
The set $S=\{0\}\cup\{1/n:n\ge1\}$ has open complement in the unit interval given by the intervals $(1/(n+1),1/n)$ for $n\ge1$. Use Proposition~\ref{p:compact} and take reciprocals on its positive part. Adjoining zero gives $\NN$. Addition and multiplication on it are the restrictions of the real operations. Any sentence of first-order arithmetic can be translated by relativizing each quantifier to this definable set. The undecidability of true arithmetic gives the claim \cite{Soare}.
\end{proof}

This argument also shows why using a single parameter is meaningful. Arbitrary compact subsets of a line have a common formula for which the input parameter is only a point of the original tag space. In the effective case the point is rational and can be given by an integer ratio, even when the compact set contains no point given to the program.

\subsection{Larger arities and slices}

If $N'\ge N$, append zero subspaces. The map $j$ on rank vectors has coordinates $j(r)(S)=r(S\cap[N])$. Restriction to the first $N$ labels takes the larger closed cone into the smaller one, since it does so on individual arrangements and is linear and continuous. The map $j$ takes the smaller cone into the larger one and is a right inverse to restriction. Its image in the larger cone is cut out by
\[
 \sum_{i=N+1}^{N'} r(\{i\})=0.
\]
Indeed the difference between the rank of a set and that of its restriction is bounded above by the sum of the removed singleton ranks, first for individual arrangements and hence throughout the cone. The normalization agrees on this face. This transfers the definability assertions to all larger arities.

For the strict-positivity problem take the form on the restriction and add the displayed sum. A point at which the restriction has total rank zero either is zero or has positive added term. Conversely a zero on the smaller base lifts under $j$. This proves undecidability at all larger arities. One can retain a span of four forms in this argument for the constructed inputs by incorporating the new sum into the defect form, whose coefficient in \eqref{e:uncond} is strictly positive.

The rational affine slice problem is undecidable already with the constraints
\[
 \total=1,\qquad \del=0,\qquad x=a_e,\qquad y=a_e^2.
\]
Use the computation that deletes a whole interval on halting. The normalizing equation is necessary to exclude the origin for homogeneous formulations. Even on the nonempty instances, the maximum in Example~\ref{x:noncompute} precludes a general algorithm for accurate constrained optimization.

\section{Scope and further questions}\label{s:end}

The argument has two sources of universality. The rejection program gives a fixed face for one effectively closed set. The compact family in \sect{s:tags} then makes the choice of an arbitrary closed convex set a choice of a point of a parabola. The second step uses real parameters for arbitrary sets. Rational parameters suffice for a computably enumerated complement, and for these parameters the exposure computation gives integer data after clearing denominators.

Several questions distinguish the different uses of closure in the proof.

\paragraph{The number of subspaces.}
The gate translation gives an explicit count in terms of a presentation, but there is a large cost in going from a universal program to a concrete list. It would be interesting to bound the smallest arity for which a single normalized face projects onto a set with infinitely many isolated contact parameters. Sun's threshold for nonsemialgebraicity \cite{Sun} does not give such a bound by itself.

\paragraph{Penalties for a specified supporting form.}
For a weakly valid affine form on the projected face, when does some finite penalty work on the full cone? The finite-depth criterion of \thm{t:outer} suffices, and a variant using selected traces works for our tangent forms. Proposition~\ref{p:obstruction} limits what one can demand of a total computable rule. It leaves open the geometry of individual support directions for which no finite-stage proof is known.

\paragraph{Weak validity on the full cone.}
The four-form reduction for strict positivity supplies nonnegativity in every case. The reduction in \thm{t:complexity} for weak validity takes place on a face. The finite-field enumeration in Proposition~\ref{p:obstruction} rules out using that second reduction unchanged for the full cone. Determining weak validity there requires further ideas.

\paragraph{Exposure at arbitrary parameters.}
For an arbitrary real parameter the section at contact is exposed inside the first face when it is nonempty. The finite penalty argument uses the separation of the isolated parameter from all others and a prescribed terminating expansion. Neither feature is available at a general Cantor parameter. It would be useful to know whether a different fixed rank construction realizes every nonempty compact convex set as the image of a face exposed directly on the entire base.

\phantomsection

\end{document}